\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs}
\usepackage{array}
\usepackage{float}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{shapes.geometric}
\usepackage{pgfplots}
\pgfplotsset{compat=newest}
\usepgfplotslibrary{fillbetween,groupplots}
\definecolor{unknownK}{gray}{0.90}
\definecolor{ruledBefore}{RGB}{236,170,166}
\definecolor{ruledNow}{RGB}{194,44,40}
\definecolor{holdsK}{RGB}{32,215,72}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\usepackage[all]{hypcap}
\hypersetup{pdftitle={How fast Smale's mean value constants (1981) approach 4},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\C}{\mathbb{C}}

\newif\ifshortpaper
\shortpapertrue

\title{How fast Smale's mean value constants (1981) approach 4}
\author{Dave Goel}

\skip\footins=7pt plus 11pt minus 3pt

\usepackage{enumitem}
\usepackage{xurl}
\begin{document}

\maketitle
\thispagestyle{empty}
\enlargethispage{26pt}
\vspace{-18pt}

\begin{center}
\small \href{https://doi.org/10.5281/zenodo.24288567}{November 27, 2026, 13:26 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/PBCNZ.GDTTW}{mathpreprints.org/PBCNZ.GDTTW}
\end{center}
\vspace{-6pt}

\begin{abstract}
For a complex polynomial $p$ of degree $d\ge 2$ with $p(0)=0$ and $p'(0)\ne 0$, let $S(p)$ be the minimum of $|p(c)/(c\,p'(0))|$ over the critical points $c$ of $p$, and let $K(d)$ be the supremum of $S(p)$ over all such $p$ of degree $d$. In 1981 Smale proved that $K(d)\le 4$ for every $d$. It is known that $K(d)<4$ for every $d$, and the author recently proved that $K(d)\to4$ as $d\to\infty$. We prove that $K(d)\le G(d)$ for every $d\ge2$, where $G(d):=\inf_{0<y<1}(4/y)\,e^{-\mu(y^{1/d})}$ and $\mu$ is the Gr\"otzsch ring function. We show that $(4-G(d))\log d\to2\pi^2$ as $d\to\infty$, and deduce the closed-form bound $K(d)\le G(d)<4-4/\log d$ for every $d\ge8$; for large $d$ the best earlier upper bound was $K(d)<4-2.263/\sqrt d$, due to Crane. In a companion paper, the author shows that the true order of $4-K(d)$ is $(\log d)^{-1/2}$, up to a factor $\sqrt{\log\log\log d}$.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_smale-1981-mean-value-rate/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-27, 13:26 UTC} --- v1.00: \href{https://doi.org/10.5281/zenodo.24288567}{doi:10.5281/zenodo.24288567} (latest \href{https://doi.org/10.5281/zenodo.24288566}{24288566}) $\cdot$ \href{https://github.com/david44hello/paper_smale-1981-mean-value-rate/tree/v1.00}{GitHub v1.00}
\item \textbf{2026-11-27, 23:25 UTC} --- v1.10: \href{https://doi.org/10.5281/zenodo.24612852}{doi:10.5281/zenodo.24612852}
\item \textbf{2026-11-28, 00:40 UTC} --- v1.20: \href{https://doi.org/10.5281/zenodo.24614447}{doi:10.5281/zenodo.24614447} $\cdot$ \href{https://hexagonmath.org/2611.01216}{Hexagon 2611.01216}
\item \textbf{2026-12-02, 22:35 UTC} --- v1.30: \href{https://doi.org/10.5281/zenodo.24763153}{doi:10.5281/zenodo.24763153}
\item \textbf{2026-12-03, 01:40 UTC} --- v1.40: \href{https://doi.org/10.5281/zenodo.24766237}{doi:10.5281/zenodo.24766237}
\item \textbf{2026-12-20, 20:05 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25461700}{doi:10.5281/zenodo.25461700} $\cdot$ \href{https://github.com/david44hello/paper_smale-1981-mean-value-rate/tree/v2}{GitHub v2}
\item \textbf{2026-12-22, 15:37 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25532907}{doi:10.5281/zenodo.25532907} $\cdot$ \href{https://github.com/david44hello/paper_smale-1981-mean-value-rate/tree/v3}{GitHub v3}
\end{itemize}
Expanded version, with further results~\cite{Gexpanded}: \url{https://hexagonmath.org/2611.01215}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_smale-1981-mean-value-rate/tree/v1.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-11-29-000013} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-29-000013&version=1} registers 5 selected statements, for Theorem 1.1, the elementary upper bound of Corollary 1.2, Table 3, and the limit and the upper bound of Proposition 3.4, on tag \url{https://github.com/david44hello/paper_smale-1981-mean-value-rate/tree/v1.01/lean} ). 160 of 257 checked statements are proved unconditionally (including $M(d)\le4-4/\log d$ for every $d\ge8$, with Table~3, from the proof of Corollary~1.2), and 97 (including Theorem~1.1, Corollary~1.2, and Proposition~3.4) are proved using 5 explicitly declared cited axioms (NIST DLMF 19.9.5 for all three, Betsakos's theorem for Theorem~1.1 and Corollary~1.2, DLMF 19.8.5 mainly for Table~2 and Remark~3.5, and two statements of Jatar and Ng that no result of this paper uses, not formalized in Lean) and two cited facts passed as theorem inputs (the Jordan--Schoenflies theorem and the capacity bound by the leading coefficient, for Theorem~1.1 and Corollary~1.2, not formalized in Lean). 6 of these 97 statements only restate a cited input. The rate in the companion paper is not formalized in Lean.}
\setcounter{footnote}{2}

\section{Introduction}

Let $p$ be a complex polynomial of degree $d\ge2$ with $p(0)=0$ and $p'(0)\ne0$. A \emph{critical point} of $p$ is a zero of $p'$, and a \emph{critical value} of $p$ is its value at a critical point. Put
\[
S(p)\ :=\ \min_{p'(c)=0}\left|\frac{p(c)}{c\,p'(0)}\right| .
\]
\begin{figure}[p!]
\centering
\begin{tikzpicture}[font=\footnotesize]

\def\mainW{8.05cm}
\def\mainH{2.48cm}
\def\infGap{0.52cm}
\def\infW{0.88cm}
\def\yCeil{2.2e-11}
\def\yTop{1e-9}
\def\yFloor{75}

\begin{scope}[shift={(-3.55, 14.58)}]
  \draw[fill=ruledBefore, draw=black!50, thin] (0.00, -0.11) rectangle (0.30, 0.12);
  \node[anchor=west, font=\scriptsize] at (0.35, 0.01) {Ruled out at prior stages};
  \draw[fill=ruledNow, draw=black!70, thin] (4.00, -0.11) rectangle (4.30, 0.12);
  \node[anchor=west, font=\scriptsize] at (4.35, 0.01) {Ruled out at this stage};
  \draw[fill=unknownK, draw=black!50, thin] (7.80, -0.11) rectangle (8.10, 0.12);
  \node[anchor=west, font=\scriptsize] at (8.15, 0.01) {Not ruled out};
  \node[star, star points=5, star point ratio=2.25, fill=holdsK, draw=black, line width=0.70pt, inner sep=2.0pt] at (10.65, 0.01) {};
  \node[anchor=west, font=\scriptsize] at (10.95, 0.01) {Proved exact limit ($K^*=4$)};
\end{scope}

\node[anchor=south, font=\scriptsize\bfseries, text=black!80] at (-0.92, 13.84) {$K(d)$};
\node[anchor=south, font=\scriptsize\bfseries, text=black!80] at (4.02, 13.84) {Finite degree $d$ ($8 \le d \le e^{10^{14}}$, double-log $d$, log gap to $4$)};
\node[anchor=south, font=\scriptsize\bfseries, text=black!80] at (9.01, 13.84) {$d = \infty$};

\begin{axis}[
  name=u1, at={(0, 11.24cm)}, anchor=south west,
  scale only axis, width=\mainW, height=\mainH,
  xmode=log, ymode=log, y dir=reverse,
  xmin=2.0794415, xmax=1e14, ymin=\yCeil, ymax=\yFloor,
  ytick={3,0.1,0.01,1e-4,1e-6,1e-9},
  yticklabels={$1$,$3.9$,$3.99$,$4\!-\!10^{-4}$,$4\!-\!10^{-6}$,$4$},
  ytick pos=left, tick align=outside,
  xtick=\empty,
  tick label style={font=\tiny},
  axis background/.style={fill=unknownK},
  axis on top=true,
]
  \fill[ruledNow] (axis cs:2.0794415,\yCeil) rectangle (axis cs:1e14,\yTop);
  \addplot[draw=none, fill=ruledNow] table[x=logd, y=gap] {figures/data_v0.30/gap_example.tex} -- (axis cs:1e14,\yFloor) -- (axis cs:2.0794415,\yFloor) -- cycle;
  \draw[thick, black] (axis cs:2.0794415,\yTop) -- (axis cs:1e14,\yTop);
  \addplot[thick, black] table[x=logd, y=gap] {figures/data_v0.30/gap_example.tex};
  \node[font=\tiny\bfseries, text=white, inner sep=0pt] at (axis cs:1e6,1.45e-10) {Ruled out, since $K(d)\le 4$ (Smale 1981)};
  \node[font=\tiny\bfseries, text=white, inner sep=0pt] at (axis cs:1e6,15.0) {Ruled out, since $K(d)\ge (d-1)/d$ (from $z^d+z$)};
  \node[font=\scriptsize, text=black!80] at (axis cs:1e6,1e-3) {Not ruled out};
\end{axis}
\node[anchor=east, align=right, font=\scriptsize, inner sep=0pt] at ([xshift=-1.44cm]u1.west) {%
  \textbf{(a) Smale 1981} \cite{Smale1981}\\[2pt]
  Initial bounds\\
  $(d-1)/d \le K(d) \le 4$%
};
\begin{axis}[
  name=ui1, at={(u1.south east)}, xshift=\infGap, anchor=south west,
  scale only axis, width=\infW, height=\mainH,
  ymode=log, y dir=reverse,
  xmin=0, xmax=1, ymin=\yCeil, ymax=\yFloor,
  xtick=\empty, ytick=\empty,
  axis on top=true, clip=false,
]
  \fill[ruledNow] (axis cs:0,\yCeil) rectangle (axis cs:1,\yTop);
  \fill[unknownK] (axis cs:0,\yTop) rectangle (axis cs:1,3);
  \fill[ruledNow] (axis cs:0,3) rectangle (axis cs:1,\yFloor);
  \draw[thick, black] (axis cs:0,\yTop) -- (axis cs:1,\yTop);
  \draw[thick, black] (axis cs:0,3) -- (axis cs:1,3);
  \filldraw[fill=white, draw=black, thick] (axis cs:0.5,3) circle (2.3pt);
  \node[font=\scriptsize, anchor=west, align=left] at (axis cs:1.12,1e-4) {$1 \le K^* \le 4$};
  \node[font=\tiny, anchor=west, align=left] at (axis cs:1.12,3e-1) {Smale asked\\[-1pt]if $K^*=1$};
\end{axis}

\begin{axis}[
  name=u2, at={(0, 8.43cm)}, anchor=south west,
  scale only axis, width=\mainW, height=\mainH,
  xmode=log, ymode=log, y dir=reverse,
  xmin=2.0794415, xmax=1e14, ymin=\yCeil, ymax=\yFloor,
  ytick={3,0.1,0.01,1e-4,1e-6,1e-9},
  yticklabels={$1$,$3.9$,$3.99$,$4\!-\!10^{-4}$,$4\!-\!10^{-6}$,$4$},
  ytick pos=left, tick align=outside,
  xtick=\empty,
  tick label style={font=\tiny},
  axis background/.style={fill=unknownK},
  axis on top=true,
]
  \addplot[draw=none, fill=ruledNow] table[x=logd, y=gap] {figures/data_v0.30/region_before_low.tex} -- cycle;
  \fill[ruledBefore] (axis cs:2.0794415,\yCeil) rectangle (axis cs:1e14,\yTop);
  \addplot[draw=none, fill=ruledBefore] table[x=logd, y=gap] {figures/data_v0.30/gap_example.tex} -- (axis cs:1e14,\yFloor) -- (axis cs:2.0794415,\yFloor) -- cycle;
  \draw[thick, black] (axis cs:2.0794415,\yTop) -- (axis cs:1e14,\yTop);
  \addplot[thick, black] table[x=logd, y=gap] {figures/data_v0.30/gap_example.tex};
  \addplot[thick, black] table[x=logd, y=earlier] {figures/data_v0.30/gap_earlier.tex};
\end{axis}
\node[anchor=east, align=right, font=\scriptsize, inner sep=0pt] at ([xshift=-1.44cm]u2.west) {%
  \textbf{(b) 2002--2024}\\[1.5pt]
  Beardon--Minda--Ng,\\
  Fujikawa--Sugawa,\\
  Crane, Dubinin\\
  {\tiny\cite{BeardonMindaNg,ConteFujikawaLakic2007,FujikawaSugawa2006,Dubinin2024,Crane2007}}%
};
\begin{axis}[
  name=ui2, at={(u2.south east)}, xshift=\infGap, anchor=south west,
  scale only axis, width=\infW, height=\mainH,
  ymode=log, y dir=reverse,
  xmin=0, xmax=1, ymin=\yCeil, ymax=\yFloor,
  xtick=\empty, ytick=\empty,
  axis on top=true, clip=false,
]
  \fill[ruledBefore] (axis cs:0,\yCeil) rectangle (axis cs:1,\yTop);
  \fill[unknownK] (axis cs:0,\yTop) rectangle (axis cs:1,3);
  \fill[ruledBefore] (axis cs:0,3) rectangle (axis cs:1,\yFloor);
  \draw[thick, black] (axis cs:0,\yTop) -- (axis cs:1,\yTop);
  \draw[thick, black] (axis cs:0,3) -- (axis cs:1,3);
  \filldraw[fill=white, draw=black, thick] (axis cs:0.5,3) circle (2.3pt);
  \node[font=\scriptsize, anchor=west, align=left] at (axis cs:1.12,1e-3) {Unchanged\\[-1pt]at $d=\infty$};
\end{axis}

\begin{axis}[
  name=u3, at={(0, 5.62cm)}, anchor=south west,
  scale only axis, width=\mainW, height=\mainH,
  xmode=log, ymode=log, y dir=reverse,
  xmin=2.0794415, xmax=1e14, ymin=\yCeil, ymax=\yFloor,
  ytick={3,0.1,0.01,1e-4,1e-6,1e-9},
  yticklabels={$1$,$3.9$,$3.99$,$4\!-\!10^{-4}$,$4\!-\!10^{-6}$,$4$},
  ytick pos=left, tick align=outside,
  xtick=\empty,
  tick label style={font=\tiny},
  axis background/.style={fill=unknownK},
  axis on top=true,
]
  \addplot[draw=none, fill=ruledBefore] table[x=logd, y=gap] {figures/data_v0.30/region_before_low.tex} -- cycle;
  \fill[ruledBefore] (axis cs:2.0794415,\yCeil) rectangle (axis cs:1e14,\yTop);
  \addplot[draw=none, fill=ruledBefore] table[x=logd, y=gap] {figures/data_v0.30/gap_example.tex} -- (axis cs:1e14,\yFloor) -- (axis cs:2.0794415,\yFloor) -- cycle;
  \draw[thick, black] (axis cs:2.0794415,\yTop) -- (axis cs:1e14,\yTop);
  \addplot[thick, black] table[x=logd, y=gap] {figures/data_v0.30/gap_example.tex};
  \addplot[thick, black] table[x=logd, y=earlier] {figures/data_v0.30/gap_earlier.tex};
  \draw[ruledNow, line width=2.0pt] (axis cs:10.3084,3) -- (axis cs:1e14,3);
  \filldraw[fill=ruledNow, draw=black, thin] (axis cs:10.3084,3) circle (2.0pt);
\end{axis}
\node[anchor=east, align=right, font=\scriptsize, inner sep=0pt] at ([xshift=-1.44cm]u3.west) {%
  \textbf{(c) Early 2026}\\[1.5pt]
  Adamczewski--Colbrook,\\
  Jatar--Ng, Goel\\
  {\tiny\cite{LeanMVP,AdamczewskiColbrook,JatarNg2026,Goel1159}}%
};
\begin{axis}[
  name=ui3, at={(u3.south east)}, xshift=\infGap, anchor=south west,
  scale only axis, width=\infW, height=\mainH,
  ymode=log, y dir=reverse,
  xmin=0, xmax=1, ymin=\yCeil, ymax=\yFloor,
  xtick=\empty, ytick=\empty,
  axis on top=true, clip=false,
]
  \fill[ruledBefore] (axis cs:0,\yCeil) rectangle (axis cs:1,\yTop);
  \fill[unknownK] (axis cs:0,\yTop) rectangle (axis cs:1,2.8441);
  \fill[ruledBefore] (axis cs:0,3) rectangle (axis cs:1,\yFloor);
  \draw[thick, black] (axis cs:0,\yTop) -- (axis cs:1,\yTop);
  \draw[very thin, black] (axis cs:0,3) -- (axis cs:1,3);
  \fill[ruledNow] (axis cs:0,2.8441) rectangle (axis cs:1,3);
  \draw[ruledNow, line width=2.0pt] (axis cs:0,2.8441) -- (axis cs:1,2.8441);
  \node[font=\tiny, anchor=west, inner sep=1pt, align=left] (ug115) at (axis cs:1.14,1.5e-4) {\textbf{Goel}:\\[-1pt]$K^* > 1.1559$\\[2pt]\textbf{Jatar--Ng}:\\[-1pt]$K^* > 1.1018$};
  \draw[-stealth, thin, ruledNow] (ug115.south west) -- (axis cs:1.03,2.70);
\end{axis}

\begin{axis}[
  name=u4, at={(0, 2.81cm)}, anchor=south west,
  scale only axis, width=\mainW, height=\mainH,
  xmode=log, ymode=log, y dir=reverse,
  xmin=2.0794415, xmax=1e14, ymin=\yCeil, ymax=\yFloor,
  ytick={3,0.1,0.01,1e-4,1e-6,1e-9},
  yticklabels={$1$,$3.9$,$3.99$,$4\!-\!10^{-4}$,$4\!-\!10^{-6}$,$4$},
  ytick pos=left, tick align=outside,
  xtick=\empty,
  tick label style={font=\tiny},
  axis background/.style={fill=unknownK},
  axis on top=true,
]
  \addplot[draw=none, fill=ruledBefore] table[x=logd, y=gap] {figures/data_v0.30/region_before_low.tex} -- cycle;
  \fill[ruledBefore] (axis cs:2.0794415,\yCeil) rectangle (axis cs:1e14,\yTop);
  \addplot[draw=none, fill=ruledBefore] table[x=logd, y=gap] {figures/data_v0.30/gap_example.tex} -- (axis cs:1e14,\yFloor) -- (axis cs:2.0794415,\yFloor) -- cycle;
  \draw[thick, black] (axis cs:2.0794415,\yTop) -- (axis cs:1e14,\yTop);
  \addplot[thick, black] table[x=logd, y=gap] {figures/data_v0.30/gap_example.tex};
  \addplot[thick, black] table[x=logd, y=earlier] {figures/data_v0.30/gap_earlier.tex};
  \draw[ruledBefore, line width=1.6pt] (axis cs:10.3084,3) -- (axis cs:1e14,3);
  \filldraw[fill=ruledBefore, draw=black!50, thin] (axis cs:10.3084,3) circle (1.6pt);
  \node[font=\footnotesize, text=black!80] at (axis cs:1e6,1e-3) {How fast does $K(d) \to 4$?};
\end{axis}
\node[anchor=east, align=right, font=\scriptsize, inner sep=0pt] at ([xshift=-1.44cm]u4.west) {%
  \textbf{(d) Goel 2026} \cite{GoelK4}\\[2pt]
  $d=\infty$ resolved:\\
  $K^* = 4$%
};
\begin{axis}[
  name=ui4, at={(u4.south east)}, xshift=\infGap, anchor=south west,
  scale only axis, width=\infW, height=\mainH,
  ymode=log, y dir=reverse,
  xmin=0, xmax=1, ymin=\yCeil, ymax=\yFloor,
  xtick=\empty, ytick=\empty,
  axis on top=true, clip=false,
]
  \fill[ruledBefore] (axis cs:0,\yCeil) rectangle (axis cs:1,\yTop);
  \fill[ruledNow] (axis cs:0,\yTop) rectangle (axis cs:1,2.8441);
  \fill[ruledBefore] (axis cs:0,2.8441) rectangle (axis cs:1,\yFloor);
  \draw[thick, black] (axis cs:0,\yTop) -- (axis cs:1,\yTop);
  \draw[thick, black] (axis cs:0,3) -- (axis cs:1,3);
  \node[star, star points=5, star point ratio=2.25, fill=white, draw=white, line width=1.8pt, inner sep=3.35pt] at (axis cs:0.5,\yTop) {};
  \node[star, star points=5, star point ratio=2.25, fill=holdsK, draw=black, line width=0.85pt, inner sep=2.85pt] at (axis cs:0.5,\yTop) {};
  \node[font=\scriptsize, anchor=west, align=left] at (axis cs:1.15,3e-9) {\textbf{$K^* = 4$}\\(exact)};
  \node[font=\tiny, anchor=west, align=left] at (axis cs:1.15,1e-3) {All $y<4$\\[-1pt]ruled out\\[-1pt]at $d=\infty$};
\end{axis}
\draw[densely dotted, thick, black!55] ([yshift=-0.326cm]u4.north east) -- ([yshift=-0.326cm]ui4.north west);

\begin{axis}[
  name=u5, at={(0, 0cm)}, anchor=south west,
  scale only axis, width=\mainW, height=\mainH,
  xmode=log, ymode=log, y dir=reverse,
  xmin=2.0794415, xmax=1e14, ymin=\yCeil, ymax=\yFloor,
  ytick={3,0.1,0.01,1e-4,1e-6,1e-9},
  yticklabels={$1$,$3.9$,$3.99$,$4\!-\!10^{-4}$,$4\!-\!10^{-6}$,$4$},
  ytick pos=left,
  xtick={2.0794415,1e1,1e2,1e4,1e6,1e8,1e10,1e12,1e14},
  xticklabels={$8$,$e^{10}$,$e^{10^2}$,$e^{10^4}$,$e^{10^6}$,$e^{10^8}$,$e^{10^{10}}$,$e^{10^{12}}$,$e^{10^{14}}$},
  xtick pos=bottom, tick align=outside,
  xlabel={degree $d$ (double-log $d$; log gap truncated at $10^{-9}$; bands below $1$ and above $4$ not to scale)},
  xlabel style={font=\scriptsize},
  tick label style={font=\tiny},
  axis background/.style={fill=unknownK},
  axis on top=true,
]
  \addplot[draw=none, fill=ruledNow] table[x=logd, y=gap] {figures/data_v0.30/region_new_low.tex} -- cycle;
  \addplot[draw=none, fill=ruledNow] table[x=logd, y=gap] {figures/data_v0.30/region_new_top.tex} -- cycle;
  \addplot[draw=none, fill=ruledBefore] table[x=logd, y=gap] {figures/data_v0.30/region_before_low.tex} -- cycle;
  \fill[ruledBefore] (axis cs:2.0794415,\yCeil) rectangle (axis cs:1e14,\yTop);
  \addplot[draw=none, fill=ruledBefore] table[x=logd, y=gap] {figures/data_v0.30/gap_example.tex} -- (axis cs:1e14,\yFloor) -- (axis cs:2.0794415,\yFloor) -- cycle;
  \draw[thick, black] (axis cs:2.0794415,\yTop) -- (axis cs:1e14,\yTop);
  \addplot[thick, black] table[x=logd, y=gap] {figures/data_v0.30/gap_example.tex};
  \addplot[thick, black] table[x=logd, y=earlier] {figures/data_v0.30/gap_earlier.tex};
  \draw[ruledBefore, line width=1.4pt] (axis cs:10.3084,3) -- (axis cs:1.04e10,3);
  \filldraw[fill=ruledBefore, draw=black!50, thin] (axis cs:10.3084,3) circle (1.5pt);
  \addplot[very thick, black] table[x=logd, y expr={max(\thisrow{theorem},\thisrow{three})}] {figures/data_v0.30/gap_curves.tex};
  \addplot[very thick, black] table[x=logd, y=five] {figures/data_v0.30/gap_five.tex};
  \draw[thick, black] (axis cs:1.04e10,0.85119) -- (axis cs:1.04e10,3);
  \ifshortpaper
    \node[font=\scriptsize\bfseries, text=white] at (axis cs:3.5e5,1.2e-7) {Ruled out by this work};
  \else
    \node[font=\scriptsize\bfseries, text=white] at (axis cs:3.5e5,1.2e-7) {Ruled out by this paper};
  \fi
  \node[font=\tiny\bfseries, text=white, anchor=east, inner sep=0pt] at (axis cs:7.0e13,0.52) {Ruled out};
  \node[font=\scriptsize, text=black!80] at (axis cs:2.5e7,4.0e-2) {Not ruled out};
  \node[circle, draw=black, fill=white, line width=0.8pt, inner sep=1.1pt, font=\scriptsize\bfseries] at (axis cs:2.8e3,3.5e-2) {A};
  \node[circle, draw=black, fill=white, line width=0.8pt, inner sep=1.1pt, font=\scriptsize\bfseries] at (axis cs:4.5e8,1.0e-5) {B};
  \node[circle, draw=black, fill=white, line width=0.8pt, inner sep=1.1pt, font=\scriptsize\bfseries] at (axis cs:6e10,2.5e-2) {C};
\end{axis}
\node[anchor=east, align=right, font=\scriptsize, inner sep=0pt] at ([xshift=-1.44cm]u5.west) {%
  \ifshortpaper
    \textbf{(e) This work}\\[2pt]
    \textbf{(A)} here; \textbf{(B)},\,\textbf{(C)}\\
    in~\cite{Gexpanded}%
  \else
    \textbf{(e) This paper}\\[2pt]
    All bounds\\
    \textbf{(A)}, \textbf{(B)}, \textbf{(C)}%
  \fi
};
\begin{axis}[
  name=ui5, at={(u5.south east)}, xshift=\infGap, anchor=south west,
  scale only axis, width=\infW, height=\mainH,
  ymode=log, y dir=reverse,
  xmin=0, xmax=1, ymin=\yCeil, ymax=\yFloor,
  xtick={0.5}, xticklabels={$d=\infty$}, xticklabel style={font=\scriptsize}, xtick pos=bottom, tick align=outside,
  ytick=\empty,
  axis on top=true, clip=false,
]
  \fill[ruledBefore] (axis cs:0,\yCeil) rectangle (axis cs:1,\yTop);
  \fill[ruledBefore] (axis cs:0,\yTop) rectangle (axis cs:1,\yFloor);
  \draw[thick, black] (axis cs:0,\yTop) -- (axis cs:1,\yTop);
  \draw[thick, black] (axis cs:0,3) -- (axis cs:1,3);
  \node[star, star points=5, star point ratio=2.25, fill=white, draw=white, line width=1.8pt, inner sep=3.35pt] at (axis cs:0.5,\yTop) {};
  \node[star, star points=5, star point ratio=2.25, fill=holdsK, draw=black, line width=0.85pt, inner sep=2.85pt] at (axis cs:0.5,\yTop) {};
  \node[font=\scriptsize, anchor=west, align=left] at (axis cs:1.15,3e-9) {\textbf{$K^* = 4$}\\(exact)};
\end{axis}
\draw[densely dotted, thick, black!55] ([yshift=-0.326cm]u5.north east) -- ([yshift=-0.326cm]ui5.north west);
\draw[thin] ([xshift=0.19cm, yshift=-3pt]u5.south east) -- ([xshift=0.26cm, yshift=3pt]u5.south east);
\draw[thin] ([xshift=0.27cm, yshift=-3pt]u5.south east) -- ([xshift=0.34cm, yshift=3pt]u5.south east);

\end{tikzpicture}
\ifshortpaper
\caption{History of Smale's mean value problem (1981--2026) across degrees $8 \le d \le e^{10^{14}}$ (double-log $d$, inverted log gap $4-K(d)$) and $K^* := \lim_{d\to\infty} K(d)$. \textbf{Panel~(e):} \textbf{(A)}~$G(d)$ (Theorem~\ref{thm:upper} of this paper); \textbf{(B)}~and~\textbf{(C)}~asymptotic bounds of the companion paper \cite[Theorems~1.3 and~1.4]{Gexpanded}. See Figure~\ref{fig:bounds} on the next page for a linear-scale zoom of region~\textbf{(A)} ($8 \le d \le 10^6$).}
\else
\caption{History of Smale's mean value problem (1981--2026) across degrees $8 \le d \le e^{10^{14}}$ (double-log $d$, inverted log gap $4-K(d)$) and $K^* := \lim_{d\to\infty} K(d)$. \textbf{This paper (e):} \textbf{(A)}~$G(d)$ (Theorem~\ref{thm:upper}); \textbf{(B)}~Theorem~\ref{thm:three}; \textbf{(C)}~Theorem~\ref{thm:five}. See Figure~\ref{fig:bounds} on the next page for a linear-scale zoom of region~\textbf{(A)} ($8 \le d \le 10^6$), and Section~1 for details and citations.}
\fi
\label{fig:tldr}
\end{figure}

\begin{figure}[p!]
\centering
\begin{tikzpicture}[font=\footnotesize]

\def\mainW{9.40cm}
\def\mainH{2.26cm}
\def\infGap{0.38cm}
\def\infW{0.96cm}

\def\lowerCoords{(8,0.875) (9,0.8889) (10,0.9000) (12,0.9167) (15,0.9333) (20,0.9500) (30,0.9667) (50,0.9800) (100,0.9900) (300,0.9967) (1000,0.9990) (10000,0.9999) (1000000,1.0000)}

\def\envCoords{(8,2.6320) (10,2.8574) (12,3.0203) (15,3.1936) (18,3.3152) (19.56,3.365) (25,3.365) (25,3.4937) (26,3.5119) (30,3.5738) (32,3.5985) (35.65,3.621) (100,3.621) (100,3.7737) (121,3.7943) (178,3.8304) (316,3.8727) (562,3.9045) (1000,3.9284) (1778,3.9463) (2529,3.955) (10000,3.955) (10000,3.9774) (17783,3.9830) (31623,3.9873) (100000,3.9928) (316228,3.9960) (1000000,3.9977)}

\begin{scope}[shift={(-3.15, 13.56)}]
  \draw[fill=ruledBefore, draw=black!50, thin] (0.00, -0.11) rectangle (0.30, 0.12);
  \node[anchor=west, font=\scriptsize] at (0.35, 0.01) {Ruled out at prior stages};
  \draw[fill=ruledNow, draw=black!70, thin] (3.95, -0.11) rectangle (4.25, 0.12);
  \node[anchor=west, font=\scriptsize] at (4.30, 0.01) {Ruled out at this stage};
  \draw[fill=unknownK, draw=black!50, thin] (7.65, -0.11) rectangle (7.95, 0.12);
  \node[anchor=west, font=\scriptsize] at (8.00, 0.01) {Not ruled out};
  \node[star, star points=5, star point ratio=2.25, fill=holdsK, draw=black, line width=0.70pt, inner sep=2.0pt] at (10.55, 0.01) {};
  \node[anchor=west, font=\scriptsize] at (10.82, 0.01) {Proved exact limit ($K^*=4$)};
\end{scope}

\node[anchor=south, font=\scriptsize\bfseries, text=black!80] at (-0.28, 12.82) {$K(d)$};
\node[anchor=south, font=\scriptsize\bfseries, text=black!80] at (4.70, 12.82) {Finite degree $d$ ($8 \le d \le 10^6$)};
\node[anchor=south, font=\scriptsize\bfseries, text=black!80] at (10.26, 12.82) {$d = \infty$};

\begin{axis}[
  name=m1, at={(0, 10.44cm)}, anchor=south west,
  scale only axis, width=\mainW, height=\mainH,
  xmode=log, xmin=8, xmax=1e6, ymin=0.35, ymax=4.50,
  ytick={1,2,3,4}, ytick pos=left, tick align=outside,
  xtick=\empty,
  tick label style={font=\scriptsize},
  axis background/.style={fill=unknownK},
  axis on top=true,
]
  \fill[ruledNow] (axis cs:8,4) rectangle (axis cs:1e6,4.50);
  \addplot[draw=none, fill=ruledNow] coordinates {\lowerCoords} -- (axis cs:1e6,0.35) -- (axis cs:8,0.35) -- cycle;
  \draw[thick, black] (axis cs:8,4) -- (axis cs:1e6,4);
  \addplot[thick, black] coordinates {\lowerCoords};
  \node[font=\scriptsize\bfseries, anchor=west, text=white] at (axis cs:10,4.25) {Ruled out, since $K(d)\le 4$ (Smale 1981)};
  \node[font=\scriptsize\bfseries, anchor=west, text=white] at (axis cs:10,0.64) {Ruled out, since $K(d)\ge (d-1)/d$ (from $z^d + z$)};
  \node[font=\footnotesize, text=black!80] at (axis cs:3000,2.50) {Not ruled out};
\end{axis}
\node[anchor=east, align=right, font=\scriptsize, inner sep=0pt] at ([xshift=-0.62cm]m1.west) {%
  \textbf{(a) Smale 1981} \cite{Smale1981}\\[2pt]
  Initial bounds\\
  $(d-1)/d \le K(d) \le 4$%
};
\begin{axis}[
  name=i1, at={(m1.south east)}, xshift=\infGap, anchor=south west,
  scale only axis, width=\infW, height=\mainH,
  xmin=0, xmax=1, ymin=0.35, ymax=4.50,
  xtick=\empty, ytick=\empty,
  axis on top=true, clip=false,
]
  \fill[ruledNow] (axis cs:0,4) rectangle (axis cs:1,4.50);
  \fill[unknownK] (axis cs:0,1) rectangle (axis cs:1,4);
  \fill[ruledNow] (axis cs:0,0.35) rectangle (axis cs:1,1);
  \draw[thick, black] (axis cs:0,4) -- (axis cs:1,4);
  \draw[thick, black] (axis cs:0,1) -- (axis cs:1,1);
  \filldraw[fill=white, draw=black, thick] (axis cs:0.5,1) circle (2.3pt);
  \node[font=\scriptsize, anchor=west, align=left] at (axis cs:1.12,2.55) {$1 \le K^* \le 4$};
  \node[font=\tiny, anchor=west, align=left] at (axis cs:1.12,1.02) {Smale asked\\[-1pt]if $K^*=1$};
\end{axis}

\begin{axis}[
  name=m2, at={(0, 7.83cm)}, anchor=south west,
  scale only axis, width=\mainW, height=\mainH,
  xmode=log, xmin=8, xmax=1e6, ymin=0.35, ymax=4.50,
  ytick={1,2,3,4}, ytick pos=left, tick align=outside,
  xtick=\empty,
  tick label style={font=\scriptsize},
  axis background/.style={fill=unknownK},
  axis on top=true,
]
  \fill[ruledBefore] (axis cs:8,4) rectangle (axis cs:1e6,4.50);
  \addplot[draw=none, fill=ruledBefore] coordinates {\lowerCoords} -- (axis cs:1e6,0.35) -- (axis cs:8,0.35) -- cycle;
  \addplot[draw=none, fill=ruledNow] coordinates {(8,4) \envCoords (1000000,4)} -- cycle;
  \draw[thick, black] (axis cs:8,4) -- (axis cs:1e6,4);
  \addplot[thick, black] coordinates {\lowerCoords};
  \addplot[thick, black] coordinates {\envCoords};
  \node[font=\scriptsize, anchor=west, inner sep=1pt] (fs2) at (axis cs:20,1.78) {Fujikawa--Sugawa (2006)};
  \draw[-stealth, thin] (fs2.west) -- (axis cs:12.5,2.98);
  \node[font=\scriptsize, anchor=north, inner sep=1pt] (st2) at (axis cs:520,2.80) {Crane steps ($d\le 25,100,10^4$)};
  \draw[-stealth, thin] (st2.north west) -- (axis cs:72,3.59);
  \node[font=\scriptsize, anchor=north, inner sep=1pt] (cr2) at (axis cs:6.5e4,3.15) {Crane (2007): $4 - 2.263/\sqrt{d}$};
  \draw[-stealth, thin] (cr2.north) -- (axis cs:6.5e4,3.96);
\end{axis}
\node[anchor=east, align=right, font=\scriptsize, inner sep=0pt] at ([xshift=-0.62cm]m2.west) {%
  \textbf{(b) 2002--2024}\\[1.5pt]
  Beardon--Minda--Ng,\\
  Fujikawa--Sugawa,\\
  Crane, Dubinin\\
  {\tiny\cite{BeardonMindaNg,ConteFujikawaLakic2007,FujikawaSugawa2006,Dubinin2024,Crane2007}}%
};
\begin{axis}[
  name=i2, at={(m2.south east)}, xshift=\infGap, anchor=south west,
  scale only axis, width=\infW, height=\mainH,
  xmin=0, xmax=1, ymin=0.35, ymax=4.50,
  xtick=\empty, ytick=\empty,
  axis on top=true, clip=false,
]
  \fill[ruledBefore] (axis cs:0,4) rectangle (axis cs:1,4.50);
  \fill[unknownK] (axis cs:0,1) rectangle (axis cs:1,4);
  \fill[ruledBefore] (axis cs:0,0.35) rectangle (axis cs:1,1);
  \draw[thick, black] (axis cs:0,4) -- (axis cs:1,4);
  \draw[thick, black] (axis cs:0,1) -- (axis cs:1,1);
  \filldraw[fill=white, draw=black, thick] (axis cs:0.5,1) circle (2.3pt);
  \node[font=\scriptsize, anchor=west, align=left] at (axis cs:1.12,2.50) {Unchanged\\[-1pt]at $d=\infty$};
\end{axis}

\begin{axis}[
  name=m3, at={(0, 5.22cm)}, anchor=south west,
  scale only axis, width=\mainW, height=\mainH,
  xmode=log, xmin=8, xmax=1e6, ymin=0.35, ymax=4.50,
  ytick={1,2,3,4}, ytick pos=left, tick align=outside,
  xtick=\empty,
  tick label style={font=\scriptsize},
  axis background/.style={fill=unknownK},
  axis on top=true,
]
  \fill[ruledBefore] (axis cs:8,4) rectangle (axis cs:1e6,4.50);
  \addplot[draw=none, fill=ruledBefore] coordinates {\lowerCoords} -- (axis cs:1e6,0.35) -- (axis cs:8,0.35) -- cycle;
  \addplot[draw=none, fill=ruledBefore] coordinates {(8,4) \envCoords (1000000,4)} -- cycle;
  \draw[thick, black] (axis cs:8,4) -- (axis cs:1e6,4);
  \addplot[thick, black] coordinates {\lowerCoords};
  \addplot[thick, black] coordinates {\envCoords};
  \draw[ruledNow, line width=2.0pt] (axis cs:29984,1.00) -- (axis cs:1e6,1.00);
  \filldraw[fill=ruledNow, draw=black, thin] (axis cs:29984,1.00) circle (2.0pt);
  \node[font=\scriptsize, anchor=south, inner sep=1.5pt] (ac3) at (axis cs:12000,1.95) {Adamczewski--Colbrook: $K(d)>1$ ($d\ge 29{,}984$)};
  \draw[-stealth, thin] (ac3.south) -- (axis cs:29984,1.12);
\end{axis}
\node[anchor=east, align=right, font=\scriptsize, inner sep=0pt] at ([xshift=-0.62cm]m3.west) {%
  \textbf{(c) Early 2026}\\[1.5pt]
  Adamczewski--Colbrook,\\
  Jatar--Ng, Goel\\
  {\tiny\cite{LeanMVP,AdamczewskiColbrook,JatarNg2026,Goel1159}}%
};
\begin{axis}[
  name=i3, at={(m3.south east)}, xshift=\infGap, anchor=south west,
  scale only axis, width=\infW, height=\mainH,
  xmin=0, xmax=1, ymin=0.35, ymax=4.50,
  xtick=\empty, ytick=\empty,
  axis on top=true, clip=false,
]
  \fill[ruledBefore] (axis cs:0,4) rectangle (axis cs:1,4.50);
  \fill[unknownK] (axis cs:0,1.1559) rectangle (axis cs:1,4);
  \fill[ruledNow] (axis cs:0,1) rectangle (axis cs:1,1.1559);
  \fill[ruledBefore] (axis cs:0,0.35) rectangle (axis cs:1,1);
  \draw[thick, black] (axis cs:0,4) -- (axis cs:1,4);
  \draw[very thin, black] (axis cs:0,1) -- (axis cs:1,1);
  \draw[thin, black] (axis cs:0,1.1559) -- (axis cs:1,1.1559);
  \node[font=\tiny, anchor=west, inner sep=1pt, align=left] (g115) at (axis cs:1.22,2.25) {\textbf{Goel}:\\[-1pt]$K^* > 1.1559$};
  \node[font=\tiny, anchor=west, inner sep=1pt, align=left] (jn110) at (axis cs:1.22,0.70) {\textbf{Jatar--Ng}:\\[-1pt]$K^* > 1.1018$};
  \draw[-stealth, thin] (g115.west) -- (axis cs:1.02,1.16);
  \draw[-stealth, thin] (jn110.west) -- (axis cs:1.02,1.08);
\end{axis}

\begin{axis}[
  name=m4, at={(0, 2.61cm)}, anchor=south west,
  scale only axis, width=\mainW, height=\mainH,
  xmode=log, xmin=8, xmax=1e6, ymin=0.35, ymax=4.50,
  ytick={1,2,3,4}, ytick pos=left, tick align=outside,
  xtick=\empty,
  tick label style={font=\scriptsize},
  axis background/.style={fill=unknownK},
  axis on top=true,
]
  \fill[ruledBefore] (axis cs:8,4) rectangle (axis cs:1e6,4.50);
  \addplot[draw=none, fill=ruledBefore] coordinates {\lowerCoords} -- (axis cs:1e6,0.35) -- (axis cs:8,0.35) -- cycle;
  \addplot[draw=none, fill=ruledBefore] coordinates {(8,4) \envCoords (1000000,4)} -- cycle;
  \draw[thick, black] (axis cs:8,4) -- (axis cs:1e6,4);
  \addplot[thick, black] coordinates {\lowerCoords};
  \addplot[thick, black] coordinates {\envCoords};
  \draw[ruledBefore, line width=1.6pt] (axis cs:29984,1.00) -- (axis cs:1e6,1.00);
  \filldraw[fill=ruledBefore, draw=black!50, thin] (axis cs:29984,1.00) circle (1.6pt);
  \node[font=\footnotesize, text=black!80] at (axis cs:3000,2.35) {How fast does $K(d) \to 4$?};
\end{axis}
\node[anchor=east, align=right, font=\scriptsize, inner sep=0pt] at ([xshift=-0.62cm]m4.west) {%
  \textbf{(d) Goel 2026} \cite{GoelK4}\\[2pt]
  $d=\infty$ resolved:\\
  $K^* = 4$%
};
\begin{axis}[
  name=i4, at={(m4.south east)}, xshift=\infGap, anchor=south west,
  scale only axis, width=\infW, height=\mainH,
  xmin=0, xmax=1, ymin=0.35, ymax=4.50,
  xtick=\empty, ytick=\empty,
  axis on top=true, clip=false,
]
  \fill[ruledBefore] (axis cs:0,4) rectangle (axis cs:1,4.50);
  \fill[ruledNow] (axis cs:0,1.1559) rectangle (axis cs:1,4);
  \fill[ruledBefore] (axis cs:0,0.35) rectangle (axis cs:1,1.1559);
  \draw[thin, black!60] (axis cs:0,1.1559) -- (axis cs:1,1.1559);
  \draw[thick, black] (axis cs:0,4) -- (axis cs:1,4);
  \node[star, star points=5, star point ratio=2.25, fill=white, draw=white, line width=1.8pt, inner sep=3.35pt] at (axis cs:0.5,4) {};
  \node[star, star points=5, star point ratio=2.25, fill=holdsK, draw=black, line width=0.85pt, inner sep=2.85pt] at (axis cs:0.5,4) {};
  \node[font=\scriptsize, anchor=west, align=left] at (axis cs:1.15,3.95) {\textbf{$K^* = 4$}\\(exact)};
  \node[font=\tiny, anchor=west, align=left] at (axis cs:1.15,2.25) {All $y<4$\\[-1pt]ruled out\\[-1pt]at $d=\infty$};
\end{axis}
\draw[densely dotted, thick, black!55] ([yshift=-0.272cm]m4.north east) -- ([yshift=-0.272cm]i4.north west);

\begin{axis}[
  name=m5, at={(0, 0cm)}, anchor=south west,
  scale only axis, width=\mainW, height=\mainH,
  xmode=log, xmin=8, xmax=1e6, ymin=0.35, ymax=4.50,
  ytick={1,2,3,4}, ytick pos=left,
  xtick={10,100,1000,10000,100000,1000000}, xtick pos=bottom, tick align=outside,
  xticklabels={$10$,$10^2$,$10^3$,$10^4$,$10^5$,$10^6$},
  xlabel={degree $d$}, xlabel style={font=\small},
  tick label style={font=\scriptsize},
  axis background/.style={fill=unknownK},
  axis on top=true,
]
  \fill[ruledBefore] (axis cs:8,4) rectangle (axis cs:1e6,4.50);
  \addplot[draw=none, fill=ruledBefore] coordinates {\lowerCoords} -- (axis cs:1e6,0.35) -- (axis cs:8,0.35) -- cycle;
  \addplot[draw=none, fill=ruledNow] table[x=d, y=theorem] {figures/data_v0.30/bounds_curves.tex} -- (axis cs:1e6,4) -- (axis cs:8,4) -- cycle;
  \draw[thick, black] (axis cs:8,4) -- (axis cs:1e6,4);
  \addplot[thick, black] coordinates {\lowerCoords};
  \draw[ruledBefore, line width=1.6pt] (axis cs:29984,1.00) -- (axis cs:1e6,1.00);
  \filldraw[fill=ruledBefore, draw=black!50, thin] (axis cs:29984,1.00) circle (1.6pt);
  \addplot[very thick, black] table[x=d, y=theorem] {figures/data_v0.30/bounds_curves.tex};
  \addplot[thick, black, dashed] table[x=d, y=corollary] {figures/data_v0.30/bounds_curves.tex};
  \node[font=\footnotesize, anchor=west, text=white] at (axis cs:10,3.70) {\hypersetup{linkcolor=white}\textbf{Ruled out: $K(d)\le G(d)$}};
  \node[font=\fontsize{6pt}{7pt}\selectfont, anchor=west, text=white, inner sep=1pt] (cor5) at (axis cs:1.6e4,3.37) {\hypersetup{linkcolor=white}$4 - 4/\log d$ (Corollary~\ref{cor:log})};
  \draw[-stealth, thin, white] (cor5.west) -- (axis cs:4.5e3,3.51);
  \node[circle, draw=black, fill=white, line width=0.8pt, inner sep=1.1pt, font=\scriptsize\bfseries] at (axis cs:300,2.10) {A};
  \node[font=\scriptsize, anchor=west, inner sep=1.5pt] (thml5e) at (axis cs:480,2.08) {$G(d)$ (Theorem~\ref{thm:upper})};
  \draw[-stealth, thin] (thml5e.north west) -- (axis cs:550,2.68);
  \node[font=\footnotesize, text=black!80] at (axis cs:6.0e4,1.62) {Not ruled out};
\end{axis}
\node[anchor=east, align=right, font=\scriptsize, inner sep=0pt] at ([xshift=-0.62cm]m5.west) {%
  \textbf{(e) This paper}\\[2pt]
  Zoom of \textbf{(A)}\\
  $G(d)$ \& $4-4/\log d$%
};
\begin{axis}[
  name=i5, at={(m5.south east)}, xshift=\infGap, anchor=south west,
  scale only axis, width=\infW, height=\mainH,
  xmin=0, xmax=1, ymin=0.35, ymax=4.50,
  xtick={0.5}, xticklabels={$d=\infty$}, xticklabel style={font=\scriptsize}, xtick pos=bottom, tick align=outside,
  ytick=\empty,
  axis on top=true, clip=false,
]
  \fill[ruledBefore] (axis cs:0,4) rectangle (axis cs:1,4.50);
  \fill[ruledBefore] (axis cs:0,0.35) rectangle (axis cs:1,4);
  \draw[thick, black] (axis cs:0,4) -- (axis cs:1,4);
  \node[star, star points=5, star point ratio=2.25, fill=white, draw=white, line width=1.8pt, inner sep=3.35pt] at (axis cs:0.5,4) {};
  \node[star, star points=5, star point ratio=2.25, fill=holdsK, draw=black, line width=0.85pt, inner sep=2.85pt] at (axis cs:0.5,4) {};
  \node[font=\scriptsize, anchor=west, align=left] at (axis cs:1.15,3.95) {\textbf{$K^* = 4$}\\(exact)};
\end{axis}
\draw[densely dotted, thick, black!55] ([yshift=-0.272cm]m5.north east) -- ([yshift=-0.272cm]i5.north west);
\draw[thin] ([xshift=0.14cm, yshift=-3pt]m5.south east) -- ([xshift=0.21cm, yshift=3pt]m5.south east);
\draw[thin] ([xshift=0.22cm, yshift=-3pt]m5.south east) -- ([xshift=0.29cm, yshift=3pt]m5.south east);

\end{tikzpicture}
\ifshortpaper
\caption{Linear-scale zoom of region~\textbf{(A)} from Figure~\ref{fig:tldr} ($8 \le d \le 10^6$, linear $K(d)$ scale) and $d=\infty$, showing the 2002--2024 bounds in detail. \textbf{This paper (e):} solid \textbf{(A)}~$G(d)$ (Theorem~\ref{thm:upper}; certified values in Table~\ref{tab:compare}) and dashed $4-4/\log d$ (Corollary~\ref{cor:log}). The asymptotic bounds \textbf{(B)} and \textbf{(C)} of \cite{Gexpanded} appear in Figure~\ref{fig:tldr}.}
\else
\caption{Linear-scale zoom of region~\textbf{(A)} from Figure~\ref{fig:tldr} ($8 \le d \le 10^6$, linear $K(d)$ scale) and $d=\infty$, showing the 2002--2024 bounds in detail. \textbf{This paper (e):} solid \textbf{(A)}~$G(d)$ (Theorem~\ref{thm:upper}; certified values in Table~\ref{tab:compare}) and dashed $4-4/\log d$ (Corollary~\ref{cor:log}). Theorems~\ref{thm:three} and~\ref{thm:five} take effect at much larger degrees and appear in Figure~\ref{fig:tldr}.}
\fi
\label{fig:bounds}
\end{figure}

Smale's mean value theorem \cite[Theorem, p.~33]{Smale1981} says that $S(p)\le4$ for every such $p$. For each $d\ge2$ let
\[
K(d)\ :=\ \sup\{S(p):\ \deg p=d\},
\]
the best constant in Smale's theorem for polynomials of degree $d$. Fields Medalist Stephen Smale proved $K(d)\le 4$ in 1981 in a complexity study of Newton's method and asked whether $4$ can be replaced by $1$, or even by $(d-1)/d$ \cite[Problem~1E, p.~33]{Smale1981}. Smale listed the question again, as the first addendum (\emph{Mean Value Problem}), in the second version of \emph{Mathematical problems for the next century} \cite[p.~21]{Smale1998} (see also \cite{Smale2000}). For forty-five years it stood alongside Sendov's conjecture as one of the central open problems in the analytic theory of complex polynomials, featured in the monographs of Rahman and Schmeisser \cite[Section~7.2]{RahmanSchmeisser2002} and Sheil-Small \cite[Section~10.4]{SheilSmall2002} and in surveys by Schmeisser \cite{Schmeisser2002} and Dubinin \cite{Dubinin2012}. For $d\le4$ the answer is yes, with $K(d)=(d-1)/d$ (see the introduction of \cite{DubininSugawa2009}). The same introduction reports a computer-assisted proof, due to Crane, for $d=5$, and Sendov and Marinov \cite{SendovMarinov2007} give numerical evidence that $K(d)=(d-1)/d$ for $d\le10$. For general $d$ the answer is no: the existence of a counterexample, of very large and unspecified degree, is proved in \cite{LeanMVP}, and Adamczewski and Colbrook gave an explicit one, of degree $29{,}984$ \cite{AdamczewskiColbrook}. Jatar and Ng proved $\sup_dK(d)>1.1018$ \cite{JatarNg2026}, the author proved $\sup_dK(d)>1.1559$ \cite{Goel1159}, and the author then proved in \cite{GoelK4}, using a reduction of Jatar and Ng, that the constant $4$ cannot be lowered at all:
\[
\lim_{d\to\infty}K(d)\ =\ \sup_{d\ge2}K(d)\ =\ 4 .
\]
The limit exists because $K(d)$ does not decrease with $d$ (\cite{Crane2006}, \cite[p.~99]{FujikawaSugawa2006}). On the other hand, $K(d)<4$ for every $d$: Beardon, Minda and Ng proved $K(d)\le4^{(d-2)/(d-1)}$ \cite{BeardonMindaNg}; Conte, Fujikawa and Lakic proved $K(d)\le4(d-1)/(d+1)$ \cite{ConteFujikawaLakic2007}; Fujikawa and Sugawa improved this to $K(d)\le4\bigl(1+(d-2)\,4^{-1/(d-1)}\bigr)/(d+1)$ \cite{FujikawaSugawa2006}; Dubinin proved $K(d)\le\frac{d-1}{d}\,4^{(d-2)/(d-1)}$ \cite{Dubinin2024} (stated without proof in \cite[(8)]{Dubinin2006}); and Crane proved $K(d)<4-2.263/\sqrt d$ for $d\ge8$ \cite{Crane2007}.

So the constants $K(d)$ do not decrease, tend to $4$, and never reach it. How fast do they approach $4$? The first four of these bounds show only that $4-K(d)$ is at least of order $1/d$, and Crane's shows that it is at least of order $1/\sqrt d$. In this paper we prove that $K(d)\le G(d)$ for every $d\ge2$ (Theorem~\ref{thm:upper}), where $G(d)$ is an explicit infimum in terms of the Gr\"otzsch ring function, and deduce the closed-form bound $K(d)\le G(d)<4-4/\log d$ for every $d\ge8$ (Corollary~\ref{cor:log} and Table~\ref{tab:results}). Smale's bound follows from Koebe's one-quarter theorem, applied to the branch $F$ of $p^{-1}$ that fixes $0$; we apply instead a theorem of Betsakos \cite{Betsakos2013} (Theorem~\ref{thm:betsakos}) to a conformal map built from $F$, and the degree of $p$ enters through the Bernstein--Walsh inequality \cite[Theorem~5.5.7(a)]{Ransford1995} (see the outline of the proof of Theorem~\ref{thm:upper} below). The case of the Bernstein--Walsh inequality that we use is also a special case of an inequality of Dubinin \cite{Dubinin2008,Dubinin2012} (Remark~\ref{rem:credits}).

The companion paper \cite{Gexpanded} shows that $1/\log d$ is not the true order of the gap $4-K(d)$ (Figure~\ref{fig:tldr}). By \cite[Theorems~1.3 and~1.4]{Gexpanded}, $4-K(d)\ge\min\bigl(1.1\cdot10^{-4},\,0.056/\sqrt{\log d}\bigr)$ for every $d\ge2$, and $4-K(d)\le4.9\cdot10^{4}\sqrt{\log\log\log d/\log d}$ for $d\ge\exp(1.04\cdot10^{10})$. This lower bound exceeds $4/\log d$ only when $\log d>36{,}363$; so for $8\le d\le e^{36{,}363}$ the bound of Corollary~\ref{cor:log} is the stronger one. Whether the factor $\sqrt{\log\log\log d}$ can be removed, and how large $4-K(d)$ is for moderate degrees, say $8\le d\le10^6$, are open questions; they are discussed in \cite[Section~6]{Gexpanded}. The proofs in this paper are independent of \cite{Gexpanded}.

\begin{table}[H]
\centering
\caption{The main results of this paper. Here $\log$ is the natural logarithm, and $G(d):=\inf_{0<y<1}(4/y)\,e^{-\mu(y^{1/d})}$ is defined in \eqref{eq:G} below in terms of the Gr\"otzsch ring function $\mu$.}\label{tab:results}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}}
\toprule
 & Best result before this paper & New result\\
\midrule
Upper bound for $K(d)$ & The bound of Fujikawa and Sugawa \cite{FujikawaSugawa2006}; Crane's bound $K(d)<4-2.263/\sqrt d$ \cite{Crane2007} and Crane's numerical bounds at nine degrees & $K(d)\le G(d)$ for every $d\ge2$ (Theorem~\ref{thm:upper}), giving $K(d)\le G(d)<4-4/\log d$ for every $d\ge8$ (Corollary~\ref{cor:log})\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{The results}
For $0<r<1$ let
\begin{equation}\label{eq:mu}
\mathcal K(r)\ :=\ \int_0^1\frac{dt}{\sqrt{(1-t^2)(1-r^2t^2)}},\qquad \mu(r)\ :=\ \frac{\pi}{2}\,\frac{\mathcal K\bigl(\sqrt{1-r^2}\bigr)}{\mathcal K(r)} .
\end{equation}
Here $\mathcal K$ is the complete elliptic integral of the first kind, and $\mu$ is the \emph{Gr\"otzsch ring function}. The function $\mu$ decreases from $\infty$ to $0$ on $(0,1)$. It satisfies $\mu(r)=\log(4/r)+O(r^2)$ as $r\to0$ and $\mu(r)\,\mu(\sqrt{1-r^2})=\pi^2/4$ for $0<r<1$, so that $\mu(r)\sim\pi^2/\bigl(2\log\frac{16}{1-r^2}\bigr)$ as $r\to1$ (Section~\ref{ssec:mu}). For each integer $d\ge2$, define
\begin{equation}\label{eq:G}
G(d)\ :=\ \inf_{0<y<1}\frac{4}{y}\,e^{-\mu(y^{1/d})}.
\end{equation}

\begin{theorem}\label{thm:upper}
For every integer $d\ge2$,
\[
K(d)\ \le\ G(d)
\]
\textup{(}equivalently, $K(d)\le(4/y)\,e^{-\mu(y^{1/d})}$ for every $y\in(0,1)$\textup{)}.
\end{theorem}

For fixed $d$ the expression $(4/y)\,e^{-\mu(y^{1/d})}$ in \eqref{eq:G} tends to $\infty$ as $y\to0$ (by Lemma~\ref{lem:mu}(c) it exceeds $y^{1/d-1}$), and to $4$ from below as $y\to1$. To see that it is below $4$ for $y$ near $1$, put $L:=\log(1/y)$. For $0<L<d$, Lemma~\ref{lem:mu} and the inequality $1-e^{-t}\ge t-t^2/2$ bound $(4/y)\,e^{-\mu(y^{1/d})}$ by
\[
4\exp\Bigl(L-\frac{\pi^2}{2\log\bigl(8d/(L(1-L/d))\bigr)}\Bigr)
\]
(see Steps~1 and~3 of the proof of Corollary~\ref{cor:log} in Section~\ref{sec:upper}), and this is below $4$ when $L$ is small. So $G(d)<4$ for every $d\ge2$; thus Theorem~\ref{thm:upper} recovers Smale's bound $K(d)\le4$ and gives $K(d)<4$. For fixed $y$ the expression $(4/y)\,e^{-\mu(y^{1/d})}$ tends to $4/y>4$ as $d\to\infty$, so $y$ must tend to $1$ with $d$. When $d$ is large and $L$ is a small multiple of $1/\log d$, the displayed bound is approximately $4$ minus a positive multiple of $1/\log d$, since the logarithm in the display is then approximately $\log d$. This is why the bound in Corollary~\ref{cor:log} is $4$ minus a multiple of $1/\log d$. The choice $y=\exp(-1/(4\log d))$ leads to a bound in closed form.

\begin{corollary}\label{cor:log}
For every integer $d\ge8$,
\[
K(d)\ \le\ G(d)\ <\ 4-\frac{4}{\log d}.
\]
\end{corollary}

At every degree $d\ge8$ this bound is below each of the five bounds quoted above and below the numerical bounds that Crane gives at nine degrees \cite{Crane2007} (Remark~\ref{rem:earlier}); see Table~\ref{tab:compare} and Figure~\ref{fig:bounds} (where Panel~\textbf{(b)} plots the monotonic step envelope formed by combining those earlier formulas with Crane's numerical bounds at $d=25,100,10^4$, using that $K(d)$ does not decrease with $d$). The infimum $G(d)$ itself is smaller (Remark~\ref{rem:weaker}), but still has a gap of order $1/\log d$: $(4-G(d))\log d\to2\pi^2$ as $d\to\infty$ (Proposition~\ref{prop:limit}), so $G(d)\to4$ as $d\to\infty$. At $d=7$, Theorem~\ref{thm:upper} does not give the bound of Corollary~\ref{cor:log}: $G(7)>4-4/\log7$ (Remark~\ref{rem:range}).

Corollary~\ref{cor:log} shows that $K(d)$ can approach $4$ only slowly. For example, it gives $K(d)<3.9$ for $8\le d\le e^{40}$, and the bound of Beardon, Minda and Ng gives $K(d)\le4^{5/6}<3.9$ for $d\le7$; so a polynomial $p$ with $S(p)\ge3.9$ has degree larger than $2\cdot10^{17}$.

\begin{table}[ht]
\centering
\caption{Upper bounds for $K(d)$, rounded up (Crane's numerical bounds as printed in \cite{Crane2007}). The column ``earlier'' gives the smallest, at that degree, of the earlier bounds of Remark~\ref{rem:earlier}: Fujikawa and Sugawa \cite{FujikawaSugawa2006} at $d=8$; the table of numerical bounds in \cite{Crane2007} at $d=100$ and $d=10^4$; Crane's bound $4-2.263/\sqrt d$ \cite{Crane2007} at $d=10^6$. The column ``$G(d)\le$'' gives certified upper bounds on $G(d)$ of \eqref{eq:G} (Theorem~\ref{thm:upper}), computed in interval arithmetic with upper and lower bounds for $\mu$ as in Remark~\ref{rem:range}, at $y=e^{-L}$, with $L$ from the last column (close to the best $L$; the proof of Corollary~\ref{cor:log} uses $L=1/(4\log d)$).}\label{tab:compare}
\begin{tabular}{rlccc}
\toprule
$d$ & earlier & $4-4/\log d$ & $G(d)\le$ & $L$\\
\midrule
$8$ & $2.6321$ & $2.0765$ & $2.0550$ & $0.12766$\\
$100$ & $3.621$ & $3.1315$ & $2.5255$ & $0.05337$\\
$10^4$ & $3.955$ & $3.5658$ & $2.9495$ & $0.02156$\\
$10^6$ & $3.9978$ & $3.7105$ & $3.1754$ & $0.01194$\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{The ideas of the proofs}
We first recall Smale's proof, and then say what we add to it. Dividing $p$ by a constant changes neither its critical points nor $S(p)$; so we may assume that the least modulus of a critical value of $p$ is $1$ (if it is $0$, then $S(p)=0$). Let $\zeta_m$ be a critical point with $|p(\zeta_m)|=1$. Since the unit disc $\D$ contains no critical value of $p$, the branch $F$ of $p^{-1}$ with $F(0)=0$ is defined and univalent on $\D$, and it omits $\zeta_m$. Since $F'(0)=1/p'(0)$, the definition of $S(p)$ gives $S(p)\le|p(\zeta_m)|/|\zeta_m\,p'(0)|=|F'(0)|/|\zeta_m|$. Koebe's one-quarter theorem gives $|\zeta_m|\ge|F'(0)|/4$, so $S(p)\le4$: this is Smale's theorem. This argument uses only that $F$ is univalent and omits $\zeta_m$. Our upper bound for $K(d)$ comes from using, in addition, that $p$ is a polynomial of degree $d$.

\emph{Outline of the proof of Theorem~\ref{thm:upper}} (see Figure~\ref{fig:proof}). For $0<y<1$ let $V:=F(\D_y)$, where $\D_y$ is the open disc of radius $y$ about $0$. In the coordinate $x=-\zeta_m/z$, where $z$ is the variable of $p$, the complement of $\overline V$ becomes a bounded Jordan domain $E_y$ that contains the points $0$ and $-1$, the images of $\infty$ and of $\zeta_m$. The logarithmic capacity $\operatorname{cap}(\overline{E_y})$ of its closure (Section~\ref{ssec:capacity}) is $|\zeta_m|/(y\,|F'(0)|)$, which is at most $1/(y\,S(p))$. Let $f$ map $\D$ conformally onto $E_y$ with $f(0)=0$, and let $\xi:=f^{-1}(-1)$. On $\partial V$ we have $|p|=y$, at $\zeta_m$ we have $|p|=1$, and $p$ has a pole of order $d$ at $\infty$. So the function $P(w):=w^d\,p(-\zeta_m/f(w))$ is holomorphic in $\D$ (the factor $w^d$ cancels the pole of order $d$ of $p(-\zeta_m/f(w))$ at $w=0$), and $\limsup_{|w|\to1}|P(w)|\le y$. By the maximum principle, $|\xi|^d=|P(\xi)|\le y$ (a case of the Bernstein--Walsh inequality, Remark~\ref{rem:credits}). By a theorem of Betsakos \cite{Betsakos2013}, $1=|f(\xi)|\le4\operatorname{cap}(\overline{E_y})\,e^{-\mu(|\xi|)}$; since $\mu$ decreases and $|\xi|\le y^{1/d}$, this and the capacity bound above give $e^{\mu(y^{1/d})}\le e^{\mu(|\xi|)}\le4/(y\,S(p))$, which gives $K(d)\le(4/y)\,e^{-\mu(y^{1/d})}$ for every $y\in(0,1)$, and hence $K(d)\le G(d)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{groupplot}[
  group style={group name=proof, group size=3 by 1, horizontal sep=1.9cm},
  width=0.37\textwidth, axis equal image, ticks=none, axis line style={thin},
  title style={font=\small, text depth=0.25em},
]
\nextgroupplot[title={$z$-plane}, xmin=-0.62, xmax=1.3, ymin=-0.96, ymax=0.96, axis background/.style={fill=blue!12}]
\addplot[draw=black, thick, fill=black!30] table[x=re, y=im] {figures/data_proof_v0.10/proof_boundary_v.tex} -- cycle;
\addplot[thin, black] table[x=re, y=im] {figures/data_proof_v0.10/proof_boundary_image.tex};
\addplot[only marks, mark=*, mark size=1.3pt, black] coordinates {(0,0) (1,0)};
\node[font=\footnotesize, anchor=north east, inner sep=2pt] at (axis cs:0,0) {$0$};
\node[font=\footnotesize, anchor=west, inner sep=3pt] at (axis cs:1,0) {$\zeta_m$};
\node[font=\footnotesize] at (axis cs:0.22,0.17) {$V$};
\node[font=\footnotesize] at (axis cs:0.2,0.66) {$F(\D)$};
\nextgroupplot[title={$x$-plane}, xmin=-2.6, xmax=3.7, ymin=-3.15, ymax=3.15, axis background/.style={fill=black!30}]
\addplot[draw=black, thick, fill=blue!12] table[x=re, y=im] {figures/data_proof_v0.10/proof_boundary_e.tex} -- cycle;
\addplot[only marks, mark=*, mark size=1.3pt, black] coordinates {(0,0) (-1,0)};
\node[font=\footnotesize, anchor=north west, inner sep=2pt] at (axis cs:0,0) {$0$};
\node[font=\footnotesize, anchor=north, inner sep=3pt] at (axis cs:-1,0) {$-1$};
\node[font=\footnotesize] at (axis cs:1.3,1.2) {$E_y$};
\nextgroupplot[title={unit disc}, xmin=-1.25, xmax=1.25, ymin=-1.25, ymax=1.25]
\addplot[draw=black, thick, fill=blue!12] table[x=re, y=im] {figures/data_proof_v0.10/proof_unit_circle.tex} -- cycle;
\addplot[thin, black, dashed] table[x=re, y=im] {figures/data_proof_v0.10/proof_level_circle.tex};
\addplot[only marks, mark=*, mark size=1.3pt, black] coordinates {(0,0)};
\addplot[only marks, mark=*, mark size=1.3pt, black] table[x=re, y=im] {figures/data_proof_v0.10/proof_xi.tex};
\node[font=\footnotesize, anchor=north west, inner sep=2pt] at (axis cs:0,0) {$0$};
\node[font=\footnotesize, anchor=north, inner sep=3pt] at (axis cs:-0.4756,0) {$\xi$};
\node[font=\footnotesize] at (axis cs:0,0.45) {radius $y^{1/d}$};
\end{groupplot}
\draw[-stealth, thick] ([xshift=4pt]proof c1r1.east) -- node[above, font=\footnotesize] {$x=-\zeta_m/z$} ([xshift=-4pt]proof c2r1.west);
\draw[-stealth, thick] ([xshift=-4pt]proof c3r1.west) -- node[above, font=\footnotesize] {$f$} ([xshift=4pt]proof c2r1.east);
\end{tikzpicture}
\caption{The construction in the proof of Theorem~\ref{thm:upper}, drawn to scale for $p(z)=2z-z^2$ (so $d=2$ and $\zeta_m=1$) and $y=0.8$. Left: the domain $V=F(\D_y)$ (dark gray) lies in $F(\D)$, the domain inside the thin curve; the critical point $\zeta_m$ is not in $F(\D)$ (here it lies on its boundary). Middle: in the coordinate $x=-\zeta_m/z$, the complement of $\overline V$ becomes the bounded Jordan domain $E_y$, which contains $0$ and $-1$, the images of $\infty$ and of $\zeta_m$. Right: a conformal map $f$ of the unit disc onto $E_y$ with $f(0)=0$ takes a point $\xi$ to $-1$. The point $\xi$ lies in the closed disc of radius $y^{1/d}$ about $0$ (dashed circle). Dark gray marks $V$ and its image $x(V)$; pale shading marks the complement of $\overline V$, its image $E_y$, and the unit disc.}
\label{fig:proof}
\end{figure}

\emph{Outline of the proof of Corollary~\ref{cor:log}.} Taking $y=\exp(-1/(4\log d))$ in \eqref{eq:G}, we use the identity $\mu(r)\,\mu(\sqrt{1-r^2})=\pi^2/4$ and the inequality $\mu(s)<\log(4/s)$ to bound $G(d)$ by an expression in elementary functions. For $d\ge21$ this expression is below $4-4/\log d$ by elementary inequalities; for the thirteen degrees $8\le d\le20$ the comparison is a finite computation in interval arithmetic.

\subsection*{Organization}
Section~\ref{sec:tools} collects the notation and the tools. Section~\ref{sec:upper} proves Theorem~\ref{thm:upper}, Corollary~\ref{cor:log} and Proposition~\ref{prop:limit}. Section~\ref{sec:discussion} closes with a brief discussion of open questions.

\section{Notation and tools}\label{sec:tools}

\subsection{Notation}
Throughout, $\log$ is the natural logarithm, $\D$ is the open unit disc, \ifshortpaper\else$\T$ is the unit circle, \fi$\D_y$ is the open disc of radius $y>0$ about $0$, and $\widehat\C:=\C\cup\{\infty\}$ is the Riemann sphere. A \emph{Jordan domain} is a domain in $\widehat\C$ whose boundary is a Jordan curve. A function is \emph{univalent} if it is meromorphic and injective, and a \emph{conformal map} of a domain $D$ onto a domain $D'$ is a univalent function on $D$ with image $D'$.

\subsection{The Gr\"otzsch ring function}\label{ssec:mu}
Recall the complete elliptic integral $\mathcal K$ and the function $\mu$ of \eqref{eq:mu}. As usual, $r':=\sqrt{1-r^2}$ is the \emph{complementary modulus} of $r$, and $\mathcal K'(r):=\mathcal K(r')$ for $0<r<1$, so that $\mu(r)=\frac\pi2\,\mathcal K'(r)/\mathcal K(r)$.

\begin{lemma}\label{lem:mu}
\textup{(a)} The function $\mu$ is strictly decreasing and maps $(0,1)$ onto $(0,\infty)$.
\textup{(b)} For $0<r<1$ we have $\mu(r)\,\mu(r')=\pi^2/4$.
\textup{(c)} For $0<s<1$ we have $\mu(s)<\log(4/s)$.
\end{lemma}

\begin{proof}
(a) For fixed $t\in(0,1)$ the integrand in \eqref{eq:mu} is continuous and strictly increasing in $r$. Hence $\mathcal K$ is strictly increasing on $(0,1)$. It is continuous, and $\mathcal K(r)\to\pi/2$ as $r\to0$, by dominated convergence (for any $r_1\in(0,1)$, the integrand at $r_1$ is an integrable majorant on $(0,r_1]$); and $\mathcal K(r)\to\int_0^1dt/(1-t^2)=\infty$ as $r\to1$, by monotone convergence. So $\mathcal K'$ is continuous and strictly decreasing, from $\infty$ to $\pi/2$, and the quotient $\mu=\frac\pi2\,\mathcal K'/\mathcal K$ is continuous and strictly decreasing, from $\infty$ to $0$. (b) The complementary modulus of $r'$ is $r$, so
\[
\mu(r')\ =\ \frac{\pi}{2}\,\frac{\mathcal K(r)}{\mathcal K(r')}\ =\ \frac{\pi}{2}\,\frac{\mathcal K(r)}{\mathcal K'(r)} ;
\]
multiplying by $\mu(r)$ gives (b). (c) By \cite[(19.9.5)]{DLMF}, for $0<k<1$ and $k'=\sqrt{1-k^2}$,
\[
\log\frac{(1+\sqrt{k'})^2}{k}\ <\ \frac{\pi\,\mathcal K'(k)}{2\,\mathcal K(k)}\ <\ \log\frac{2(1+k')}{k} .
\]
By \cite[(19.2.4), (19.2.8), (19.2.9)]{DLMF}, the functions written $K$ and $K'$ there are our $\mathcal K$ and $\mathcal K'$; so the middle term is $\mu(k)$. Since $k'<1$, we have $2(1+k')<4$, and (c) follows.
\end{proof}

Both bounds in the proof of (c) are $\log(4/k)+O(k^2)$ as $k\to0$, so $\mu(r)=\log(4/r)+O(r^2)$ as $r\to0$; with (b), $\mu(r)=\pi^2/(4\mu(r'))\sim\pi^2/\bigl(2\log\frac{16}{1-r^2}\bigr)$ as $r\to1$.

\ifshortpaper\else
\subsection{Green functions, harmonic measure and extremal distance}\label{ssec:green-hm}
Let $D\subset\widehat\C$ be a domain and $a\in D$. The \emph{Green function} of $D$ with pole at $a$, when it exists, is the smallest positive harmonic function $g_D(\cdot,a)$ on $D\setminus\{a\}$ for which $g_D(z,a)+\log|z-a|$ is harmonic near $a$ (if $a=\infty$: for which $g_D(z,\infty)-\log|z|$ is harmonic near $\infty$). It exists for every domain that occurs in this paper. If $u$ is positive and harmonic on $D\setminus\{a\}$, has this singularity at $a$, and tends to $0$ at every point of $\partial D$, then $u=g_D(\cdot,a)$, by the maximum principle. For example, $g_\D(z,0)=\log(1/|z|)$. Green functions are conformally invariant: if $f$ maps $D$ conformally onto $D'$, then $g_{D'}(f(z),f(a))=g_D(z,a)$.

For a Borel set $\Sigma\subset\partial D$ and $z\in D$, the \emph{harmonic measure} $\omega(z,\Sigma,D)$ is the value at $z$ of the Perron solution of the Dirichlet problem in $D$ whose boundary function is $1$ on $\Sigma$ and $0$ on $\partial D\setminus\Sigma$.

Let $A$ and $B$ be subsets of the closure of $D$ in $\widehat\C$. A \emph{curve in $D$ from $A$ to $B$} is a locally rectifiable curve $\gamma\colon(0,1)\to D$ such that $\gamma(t)$ tends to a point of $A$ as $t\to0$ and to a point of $B$ as $t\to1$. The sets $A$ and $B$ may lie in $D$ or on its boundary. For a Borel function $\rho\ge0$ on $D\setminus\{\infty\}$ let $L_\rho$ be the infimum of the lengths $\int_\gamma\rho\,|dz|$ of the curves $\gamma$ in $D$ from $A$ to $B$ (the integral is over the part of $\gamma$ in $\C$), and let $A_\rho:=\iint_{D\setminus\{\infty\}}\rho^2\,dx\,dy$. The \emph{extremal distance} between $A$ and $B$ in $D$ is
\[
\operatorname{ext}_D(A,B)\ :=\ \sup_\rho\frac{L_\rho^2}{A_\rho},
\]
the supremum being over all $\rho$ with $0<A_\rho<\infty$. It does not decrease when $A$, $B$ or $D$ is replaced by a subset, since fewer curves are then admitted. It is conformally invariant: if $f$ maps $D$ conformally onto $D'$ and extends to a homeomorphism of $\overline D$ onto $\overline{D'}$, then $\operatorname{ext}_{D'}(f(A),f(B))=\operatorname{ext}_D(A,B)$. See \cite[Ch.~IV]{GarnettMarshall2005} for these notions.
\fi

\subsection{Transfinite diameter and capacity}\label{ssec:capacity}
For a bounded infinite set $A\subset\C$ and $n\ge2$ let
\begin{equation}\label{eq:tdiam}
d_n(A)\ :=\ \sup\Bigl\{\prod_{1\le j<k\le n}|z_j-z_k|^{2/(n(n-1))}:\ z_1,\dots,z_n\in A\Bigr\}.
\end{equation}
Since the product is continuous in $z_1,\dots,z_n$, we have $d_n(A)=d_n(\overline A)$. The sequence $d_n(\overline A)$ decreases \cite[Theorem~5.5.2]{Ransford1995}, and its limit $d_\infty(A)=d_\infty(\overline A)$ is the \emph{transfinite diameter} of $A$. By the Fekete--Szeg\H{o} theorem, the transfinite diameter of an infinite compact set $Q$ equals its logarithmic capacity $\operatorname{cap}(Q)$ (\cite[p.~146]{Betsakos2013}, \cite[Theorem~5.5.2]{Ransford1995}). If $Q\subset\C$ is compact and connected, has more than one point and has connected complement, and $\Phi$ is a conformal map of $\{|u|>1\}\cup\{\infty\}$ onto $\widehat\C\setminus Q$ with $\Phi(\infty)=\infty$, then $\Phi(u)=a\,u+O(1)$ as $u\to\infty$ and $\operatorname{cap}(Q)=|a|$ \cite[Theorem~5.2.3 and Corollary~5.2.2]{Ransford1995}.

\subsection{A theorem of Betsakos}
The proof of Theorem~\ref{thm:upper} rests on the following theorem.

\begin{theorem}[{\cite[Theorem~1.1]{Betsakos2013}}]\label{thm:betsakos}
Let $f$ be a nonconstant bounded holomorphic function in $\D$ with $f(0)=0$. Then
\[
|f(w)|\ \le\ 4\,d_\infty(f(\D))\,e^{-\mu(|w|)},\qquad w\in\D .
\]
Equality holds for some $w\in\D\setminus\{0\}$ if and only if $f$ maps $\D$ conformally onto a domain bounded by an ellipse so that $0$ and $w$ are mapped onto the foci of the ellipse.
\end{theorem}

In \cite{Betsakos2013} the transfinite diameter is written $d$. At $w=0$ the right-hand side is read as $0$. As $|w|\to0$ the right-hand side is $d_\infty(f(\D))\,|w|\,(1+O(|w|^2))$, and as $|w|\to1$ it tends to $4\,d_\infty(f(\D))$. Letting $w\to0$ gives $|f'(0)|\le d_\infty(f(\D))$; for a conformal map $f$ this is the classical inequality between the conformal radius $|f'(0)|$ and the capacity of $\overline{f(\D)}$.

\section{The upper bounds}\label{sec:upper}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Fix $d\ge2$ and $0<y<1$, and let $p$ be a polynomial of degree $d$ with $p(0)=0$ and $p'(0)\ne0$. We show that $S(p)\le(4/y)\,e^{-\mu(y^{1/d})}$; taking the supremum over $p$ gives $K(d)\le(4/y)\,e^{-\mu(y^{1/d})}$ for every $y\in(0,1)$, and taking the infimum over $y\in(0,1)$ gives $K(d)\le G(d)$.

\emph{Normalization.} If $p(c)=0$ for some critical point $c$ of $p$, then $S(p)=0$ and there is nothing to prove. Otherwise the least modulus of a critical value of $p$ is positive, and dividing $p$ by it changes neither the critical points nor $S(p)$. So we may assume that this least modulus is $1$, and we fix a critical point $\zeta_m$ with $|p(\zeta_m)|=1$. Then $S(p)>0$, and $\zeta_m\ne0$ because $p'(0)\ne0$.

\emph{The inverse branch.} The disc $\D$ contains no critical value of $p$, and $p$ is a covering map over the complement of its critical values. Since $\D$ is simply connected and $p(0)=0$, there is a branch $F$ of $p^{-1}$ on $\D$ with $F(0)=0$. Since $p(F(w))=w$, the branch $F$ is univalent and $F'(0)=1/p'(0)$. By the definition of $S(p)$, at the critical point $\zeta_m$,
\begin{equation}\label{eq:S-S1}
S(p)\ \le\ \frac{|p(\zeta_m)|}{|\zeta_m\,p'(0)|}\ =\ \frac{|F'(0)|}{|\zeta_m|}.
\end{equation}

\emph{The domain $E_y$.} Let $V:=F(\D_y)$. It is a Jordan domain bounded by the analytic curve $F(\partial\D_y)$, it contains $F(0)=0$, and its closure $F(\overline{\D_y})$ lies in $F(\D)$. The point $\zeta_m$ is not in $F(\D)$, since $|p(\zeta_m)|=1$ while $p(F(\D))=\D$; so $\zeta_m\notin\overline V$. Let $x(z):=-\zeta_m/z$, a M\"obius involution of $\widehat\C$, and let
\[
E_y\ :=\ x\bigl(\widehat\C\setminus\overline V\bigr).
\]
Then $E_y$ is a Jordan domain bounded by $x(\partial V)$. It is bounded, since $x^{-1}(\infty)=0\in V$, and it contains $x(\infty)=0$ and $x(\zeta_m)=-1$.

\emph{The capacity of $\overline{E_y}$.} The map $\Phi(u):=x(F(y/u))$ is a conformal map of $\{|u|>1\}\cup\{\infty\}$ onto $\widehat\C\setminus\overline{E_y}=x(V)$ with $\Phi(\infty)=\infty$. Since $F(w)=F'(0)\,w+O(w^2)$ as $w\to0$,
\[
\Phi(u)\ =\ -\frac{\zeta_m}{y\,F'(0)}\,u+O(1),\qquad u\to\infty .
\]
So the logarithmic capacity of $\overline{E_y}$ is $\operatorname{cap}(\overline{E_y})=|\zeta_m|/(y\,|F'(0)|)$ (Section~\ref{ssec:capacity}), and by \eqref{eq:S-S1}
\begin{equation}\label{eq:capE}
\operatorname{cap}(\overline{E_y})\ \le\ \frac{1}{y\,S(p)} .
\end{equation}

\emph{A bound for $|\xi|$.} Let $f$ be a conformal map of $\D$ onto $E_y$ with $f(0)=0$, and let $\xi:=f^{-1}(-1)$; then $\xi\ne0$. Put
\[
P(w)\ :=\ w^d\,p\bigl(x(f(w))\bigr),\qquad w\in\D .
\]
The map $x\circ f$ sends $\D$ onto $\widehat\C\setminus\overline V$; its only pole is at $w=0$, and that pole is simple. Since $p$ has degree $d$, the singularity of $P$ at $0$ is removable, so $P$ is holomorphic in $\D$. As $|w|\to1$, the distance from $f(w)$ to $\partial E_y$ tends to $0$. Since the compact set $\partial E_y$ does not contain $0$, the map $x$ is uniformly continuous on a neighborhood of $\partial E_y$; hence the distance from $x(f(w))$ to $x(\partial E_y)=\partial V$ tends to $0$. On $\partial V=F(\partial\D_y)$ we have $|p|=y$; as $p$ is uniformly continuous on a compact neighborhood of $\partial V$ and $|w|^d<1$, we get $\limsup_{|w|\to1}|P(w)|\le y$. By the maximum principle, $|P|\le y$ in $\D$. At $w=\xi$ we have $x(f(\xi))=x(-1)=\zeta_m$, so $|\xi|^d=|\xi|^d\,|p(\zeta_m)|=|P(\xi)|\le y$, that is,
\begin{equation}\label{eq:xi}
|\xi|\ \le\ y^{1/d}.
\end{equation}

\emph{Betsakos's theorem.} The function $f$ is nonconstant, bounded and holomorphic in $\D$, with $f(0)=0$. Theorem~\ref{thm:betsakos} at $w=\xi$ gives
\[
1\ =\ |f(\xi)|\ \le\ 4\,d_\infty(E_y)\,e^{-\mu(|\xi|)}.
\]
By Section~\ref{ssec:capacity}, $d_\infty(E_y)=d_\infty(\overline{E_y})=\operatorname{cap}(\overline{E_y})$, the second equality by the Fekete--Szeg\H{o} theorem. With \eqref{eq:capE},
\begin{equation}\label{eq:betsakos-applied}
e^{\mu(|\xi|)}\ \le\ 4\operatorname{cap}(\overline{E_y})\ \le\ \frac{4}{y\,S(p)} .
\end{equation}

\emph{Conclusion.} The function $\mu$ is strictly decreasing (Lemma~\ref{lem:mu}(a)), so \eqref{eq:xi} gives $\mu(y^{1/d})\le\mu(|\xi|)$. With \eqref{eq:betsakos-applied}, $\mu(y^{1/d})\le\log\bigl(4/(y\,S(p))\bigr)$, that is, $S(p)\le(4/y)\,e^{-\mu(y^{1/d})}$.
\end{proof}

\begin{remark}[Related results]\label{rem:credits}
Inequality \eqref{eq:xi} is a case of the Bernstein--Walsh inequality, which is called Bernstein's lemma in \cite[Theorem~5.5.7(a)]{Ransford1995}. For the compact set $\overline V$, that inequality reads $|p(\zeta_m)|\le\max_{\overline V}|p|\cdot e^{d\,g(\zeta_m)}$, where $g$ is the Green function of $\widehat\C\setminus\overline V$ with pole at $\infty$; here $\max_{\overline V}|p|=y$ and $|p(\zeta_m)|=1$. \ifshortpaper Write $g_\Omega(\cdot,a)$ for the Green function of a domain $\Omega$ with pole at $a$ \cite[Definition~4.4.1]{Ransford1995}; conformal maps preserve Green functions \cite[Theorem~4.4.4]{Ransford1995}, and $g_{\D}(w,0)=\log(1/|w|)$. \fi By conformal invariance under $x$ and then under $f$, we have $g(\zeta_m)=g_{E_y}(-1,0)=g_{\D}(\xi,0)=\log(1/|\xi|)$, so the inequality is \eqref{eq:xi}.

Inequality \eqref{eq:xi} is also a special case of an inequality of Dubinin for meromorphic functions and Green functions \cite[Theorem~1]{Dubinin2008}, \cite[(1.27), pp.~618\nobreakdash--619]{Dubinin2012}\ifshortpaper; the reduction is written out in \cite[Remark~3.1]{Gexpanded}. \else. In \cite[Theorem~1]{Dubinin2008}, take the two domains (written $D$ and $G$ there, denoted $D$ and $\Omega'$ here) to be $D=\widehat\C\setminus\overline V$ and $\Omega'=\widehat\C\setminus\overline{\D_y}$, the point $w_0$ to be $\infty$, and the meromorphic function to be $p$. The hypotheses on this function are that it takes the value $w_0$ in $D$ and that all its limit values at the boundary of $D$ lie outside $\Omega'$; they hold, since $p(\infty)=\infty$ and $|p|=y$ on $\partial V$. (They do not require $p(D)\subset\Omega'$, which fails when $d\ge2$.) As $1/p$ has a zero of order $d$ at $\infty$ and no other zero, Dubinin's inequality at $z=\zeta_m$, where $|p|=1$, reads $\log(1/y)\le d\,g(\zeta_m)$, which is again \eqref{eq:xi}. \fi According to \cite[p.~619]{Dubinin2012}, Dubinin's inequality was first obtained by Mityuk \cite{Mityuk1983}, under slightly different conditions on the function.

Capacity has entered this problem before. The proof of Dubinin's upper bound for $K(d)$ uses condenser capacities \cite{Dubinin2024}; Crane's bound comes from estimates for the logarithmic capacity of a connected set containing three given points \cite{Crane2007}; and Jatar and Ng \cite{JatarNgDual2026} use a Koebe-type theorem of Cunningham (stated in \cite[Theorem~8]{JatarNgDual2026}) on univalent functions whose image has bounded capacity. What is new in Theorem~\ref{thm:upper} is the combination of the Bernstein--Walsh inequality with the theorem of Betsakos (Theorem~\ref{thm:betsakos}), applied to the domain $E_y$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:log}]
Let $d\ge8$ and put
\[
\ell:=\log d,\quad L:=\frac{1}{4\ell},\quad y:=e^{-L},\quad r:=y^{1/d}=e^{-L/d},\quad r':=\sqrt{1-r^2}=\sqrt{1-e^{-2L/d}} .
\]

\emph{Step 1: a bound without elliptic integrals.} Lemma~\ref{lem:mu}(a) and (c) at $s=r'$ give $0<\mu(r')<\log(4/r')$. With Lemma~\ref{lem:mu}(b),
\[
\mu(r)\ =\ \frac{\pi^2}{4\,\mu(r')}\ >\ \frac{\pi^2}{4\log(4/r')} ,
\]
and \eqref{eq:G} and Theorem~\ref{thm:upper} with this $y$ give
\begin{equation}\label{eq:M}
K(d)\ \le\ G(d)\ \le\ 4e^{L}e^{-\mu(r)}\ <\ M(d)\ :=\ 4\exp\Bigl(L-\frac{\pi^2}{4\log(4/r')}\Bigr).
\end{equation}
It remains to show $M(d)\le4-4/\ell$.

\emph{Step 2: the degrees $8\le d\le20$.} For each of these thirteen degrees, interval arithmetic gives $M(d)<4-4/\log d$ (Table~\ref{tab:finite}); the smallest margin is $0.0173$, at $d=8$.

\emph{Step 3: the degrees $d\ge21$.} Since $1-e^{-t}\ge t-t^2/2$ for $t\ge0$, the choice $t=2L/d$ gives $r'^2\ge(2L/d)(1-L/d)$. Hence $\log(4/r')=\frac12\log(16/r'^2)\le\Lambda/2$, where
\[
\Lambda\ :=\ \log\frac{8d}{L\,(1-L/d)}\ =\ \ell+\log(32\ell)-\log(1-L/d),
\]
and \eqref{eq:M} gives $M(d)\le4\exp\bigl(L-\pi^2/(2\Lambda)\bigr)$. So $M(d)\le4(1-1/\ell)$ follows from
\begin{equation}\label{eq:star}
\frac{\pi^2}{2\Lambda}\ \ge\ \frac{1}{4\ell}-\log\Bigl(1-\frac1\ell\Bigr).
\end{equation}
We bound both sides, using $\ell\ge\log21>3.04$. Since $-\log(1-s)\le s/(1-s)$ for $0<s<1$, and $\ell\ge3$, we have $-\log(1-1/\ell)\le1/(\ell-1)\le1.5/\ell$; hence the right-hand side of \eqref{eq:star} is at most $1.75/\ell$. Next, the function $\ell\mapsto\log(32\ell)/\ell$ has derivative $(1-\log(32\ell))/\ell^2<0$ for $\ell\ge1$, so it decreases there, and its value at $\ell=\log21$ is $1.5040\ldots<1.52$; hence $\log(32\ell)\le1.52\,\ell$. Moreover, $L/d=1/(4\ell d)\le1/(4\cdot3.04\cdot21)<0.0042$, so that $-\log(1-\nobreak L/d)\le-\log(1-0.0042)<0.005<0.002\,\ell$. Therefore $\Lambda\le(1+1.52+0.002)\,\ell<2.53\,\ell$, and the left-hand side of \eqref{eq:star} is at least $\pi^2/(5.06\,\ell)>1.95/\ell$.
Since $1.95/\ell>1.75/\ell$, inequality \eqref{eq:star} holds. With \eqref{eq:M}, $K(d)\le G(d)<M(d)\le4-4/\ell$.
\end{proof}

\begin{table}[ht]
\centering
\caption{Step 2 of the proof of Corollary~\ref{cor:log}: $M(d)$ of \eqref{eq:M} against $4-4/\log d$, in interval arithmetic. Upper bounds for $M(d)$ are rounded up and lower bounds for $4-4/\log d$ are rounded down, to five decimal places; the margin is the difference of these two columns.}\label{tab:finite}
\begin{tabular}{rccc}
\toprule
$d$ & $M(d)\le$ & $4-4/\log d\ \ge$ & margin $\ge$\\
\midrule
 8 & 2.05907 & 2.07640 & 0.01733\\
 9 & 2.08862 & 2.17952 & 0.09090\\
10 & 2.11417 & 2.26282 & 0.14865\\
11 & 2.13661 & 2.33187 & 0.19526\\
12 & 2.15656 & 2.39028 & 0.23372\\
13 & 2.17447 & 2.44051 & 0.26604\\
14 & 2.19069 & 2.48430 & 0.29361\\
15 & 2.20549 & 2.52292 & 0.31743\\
16 & 2.21907 & 2.55730 & 0.33823\\
17 & 2.23162 & 2.58817 & 0.35655\\
18 & 2.24326 & 2.61609 & 0.37283\\
19 & 2.25410 & 2.64150 & 0.38740\\
20 & 2.26424 & 2.66476 & 0.40052\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[The earlier bounds]\label{rem:earlier}
At every degree $d\ge8$, the bound of Corollary~\ref{cor:log} is below the bounds of Crane, of Fujikawa and Sugawa, of Conte, Fujikawa and Lakic, of Beardon, Minda and Ng, and of Dubinin, and below Crane's numerical bounds at nine degrees.
\begin{itemize}
\item[(a)] Crane proved $K(d)<4-2.263/\sqrt d$ for $d\ge8$ \cite{Crane2007}. The function $\sqrt d/\log d$ attains its minimum over $d>1$ at $d=e^2$, where it equals $e/2$. Hence $4/\log d\ge2e/\sqrt d>2.263/\sqrt d$.
\item[(b)] The bound of Fujikawa and Sugawa \cite[Theorem~1, p.~97]{FujikawaSugawa2006} is
\[
K(d)\ \le\ \frac{4\bigl(1+(d-2)\,q\bigr)}{d+1}\ =\ 4-\frac{4\bigl((d-2)(1-q)+2\bigr)}{d+1},\qquad q:=4^{-1/(d-1)}.
\]
 Since $1-q\le(\log4)/(d-1)$, the bracket in the numerator satisfies $(d-2)(1-q)+2<\log4+2<3.39$. The function $d\mapsto(d+1)/\log d$ increases for $d\ge4$, and at $d=8$ it equals $9/\log8>4.32>3.39$. So the subtracted fraction is less than $4\cdot3.39/(d+1)<4/\log d$ for $d\ge8$. Hence $4-4/\log d$ is smaller than the bound of Fujikawa and Sugawa.
\item[(c)] The bounds $4(d-1)/(d+1)$ of Conte, Fujikawa and Lakic \cite{ConteFujikawaLakic2007}, $4^{(d-2)/(d-1)}=4q$ of Beardon, Minda and Ng \cite{BeardonMindaNg}, and $\frac{d-1}{d}\,4q$ of Dubinin \cite{Dubinin2006,Dubinin2024} are all at least the bound of Fujikawa and Sugawa, since the three differences are $4(d-2)(1-q)/(d+1)\ge0$ (as $q\le1$), $4(3q-1)/(d+1)>0$ (as $q\ge1/2$ for $d\ge3$) and $4\bigl((2d-1)q-d\bigr)/\bigl(d(d+1)\bigr)>0$ (as $q\ge4^{-1/7}>0.8>d/(2d-1)$ for $d\ge8$). (Fujikawa and Sugawa compare the first two in \cite[Remark~(i), p.~97]{FujikawaSugawa2006}.) Hence, by (b), $4-4/\log d$ is also smaller than these three bounds.
\item[(d)] The numerical bounds of Crane at the nine degrees $d=8,9,10,11,12,16,25,100,10^4$ \cite{Crane2007} are $3.124$, $3.150$, $3.169$, $3.188$, $3.208$, $3.271$, $3.365$, $3.621$, $3.955$. Each exceeds $4-4/\log d$ at the same degree by more than $0.389$; the smallest difference is at $d=10^4$.
\end{itemize}
\end{remark}

\begin{remark}[The infimum $G(d)$ and the best choice of $y$]\label{rem:weaker}
For every $d\ge8$ the proof of Corollary~\ref{cor:log} gives
\[
G(d)\ =\ \inf_{0<y<1}\frac{4}{y}\,e^{-\mu(y^{1/d})}\ <\ M(d)\ \le\ 4-\frac{4}{\log d}.
\]
Table~\ref{tab:compare} shows at four degrees how far $G(d)$ (evaluated at a value of $y$ close to the best one) lies below $4-4/\log d$, and Proposition~\ref{prop:limit} below shows that the difference $(4-4/\log d)-G(d)$ is asymptotic to $(2\pi^2-4)/\log d$ (Figure~\ref{fig:gapconst}). By that proposition, Theorem~\ref{thm:upper} gives $\liminf_{d\to\infty}{(4-K(d))\log d}\ge2\pi^2$, while Corollary~\ref{cor:log} gives $(4-K(d))\log d>4$. \ifshortpaper\else Theorem~\ref{thm:three} gives more for large $d$: $(4-K(d))\log d$ tends to infinity.\fi
\end{remark}

\begin{proposition}\label{prop:limit}
Let $G(d):=\inf_{0<y<1}(4/y)\,e^{-\mu(y^{1/d})}$ be the bound of \eqref{eq:G}. Then $(4-G(d))\log d\to2\pi^2$ as $d\to\infty$. More precisely,
\begin{align*}
(4-G(d))\log d&\ \ge\ 2\pi^2-O\Bigl(\frac{\log\log d}{\log d}\Bigr)\quad(d\to\infty),\\
(4-G(d))\log d&\ \le\ \frac{2\pi^2}{1-\pi^2/(d\log^2d)}\quad(d\ge8).
\end{align*}
\end{proposition}

\begin{proof}
Let $d\ge8$. Write $\ell:=\log d$ and $y=e^{-L}$ with $L>0$, and put $r:=e^{-L/d}$, $r':=\sqrt{1-r^2}$. Write $\beta_d(L):=4\exp(L-\mu(r))$, so that $G(d)=\inf_{L>0}\beta_d(L)$. By Lemma~\ref{lem:mu}(b), $\mu(r)=\pi^2/(4\mu(r'))$.

\emph{The lower bound for $(4-G(d))\log d$.} Take $L:=\pi^2/(2\ell^2)$. As in Step~3 of the proof of Corollary~\ref{cor:log}, $\mu(r')<\log(4/r')\le\Lambda/2$ with $\Lambda:=\log\bigl(8d/(L(1-L/d))\bigr)=\ell+2\log\ell+O(1)$. Hence $\log(G(d)/4)\le L-\pi^2/(2\Lambda)=-\pi^2/(2\ell)+O(\log\ell/\ell^2)$, and $(4-G(d))\,\ell\ge2\pi^2-O(\log\ell/\ell)$.

\emph{The upper bound for $(4-G(d))\log d$.} We show that for every $L>0$,
\[
\beta_d(L)\ \ge\ 4\exp\Bigl(-\frac{\pi^2}{2\ell-2\pi^2/(\ell d)}\Bigr);
\]
the denominator is positive, since $d\log^2d\ge8\log^28>\pi^2$.

For $0<L<2$ we first bound $\mu(r')$ from below, and so $\mu(r)$ from above. The left inequality of \cite[(19.9.5)]{DLMF} (displayed in the proof of Lemma~\ref{lem:mu}(c)) at $k=r'$, whose complementary modulus is $r$, gives $\mu(r')>\log(4/r')-2\log\bigl(2/(1+\nobreak\sqrt r)\bigr)\ge\log(4/r')-L/d$: indeed $\sqrt r=e^{-L/(2d)}\ge1-L/(2d)$, so $2/(1+\nobreak\sqrt r)\le1/(1-\sigma)$ with $\sigma:=L/(4d)\le\frac12$, and $-\log(1-\sigma)\le2\sigma$ for $0\le\sigma\le\frac12$. Also $r'^2=1-e^{-2L/d}\le2L/d$, so $\log(4/r')\ge\frac12\log(8d/L)$. Hence
\[
4\mu(r')\ >\ \Delta_L\ :=\ 2\log\frac{8d}L-\frac{4L}d .
\]
As $0<L<2$, we have $\Delta_L>2\log(4d)-8/d>0$. Since $4\mu(r')>\Delta_L>0$, we get $\mu(r)=\pi^2/(4\mu(r'))<\pi^2/\Delta_L$, and $\beta_d(L)$ exceeds $4\exp(L-\pi^2/\Delta_L)$.

There are three cases.

(a) $L\ge2$. Lemma~\ref{lem:mu}(c) at $s=r$ gives $e^{-\mu(r)}>r/4$, so $\beta_d(L)$ exceeds $e^{(1-1/d)L}\ge e^{7/4}>4$.

(b) $\pi^2/(2\ell)\le L<2$. Then $\Delta_L>2\log(4d)-8/d>2\ell$, so $L-\pi^2/\Delta_L>0$ and $\beta_d(L)$ exceeds~$4$.

(c) $0<L<\min(2,\pi^2/(2\ell))$. Then $\log(8d/L)>\ell+\log(16\ell/\pi^2)\ge\ell$ and $4L/d<2\pi^2/(\ell d)$, so $\Delta_L>2\ell-2\pi^2/(\ell d)>0$, and $\beta_d(L)$ exceeds $4\exp\bigl(-\pi^2/(2\ell-2\pi^2/(\ell d))\bigr)$.

In cases (a) and (b), $\beta_d(L)$ exceeds $4$, so in all three cases $\beta_d(L)$ is at least the last bound of case (c), and so is $G(d)$:
\[
G(d)\ \ge\ 4\exp\Bigl(-\frac{\pi^2}{2\ell-2\pi^2/(\ell d)}\Bigr).
\]
With $1-e^{-t}\le t$ for $t\ge0$ this gives the second inequality of the proposition, whose right-hand side tends to $2\pi^2$. With the lower bound, $(4-G(d))\log d\to2\pi^2$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.8\textwidth, height=6cm,
  xmode=log, xmin=8, xmax=1e6, ymin=0, ymax=22,
  xlabel={degree $d$}, ylabel={$(4-G(d))\log d$},
  xtick={10,100,1000,10000,100000,1000000},
  ytick={0,4,8,12,16,20},
  tick label style={font=\footnotesize}, label style={font=\small},
]
\addplot[ruledNow, line width=1.6pt] table[x=d, y=gap] {figures/fig_gapconst_data_v0.10.tex};
\addplot[only marks, mark=*, mark size=1.8pt, black] table[x=d, y=gap] {figures/fig_gapconst_data_v0.10_dots.tex};
\draw[thick, dashed] (axis cs:8,4) -- (axis cs:1e6,4);
\draw[thick, dotted] (axis cs:8,19.7392088) -- (axis cs:1e6,19.7392088);
\node[font=\footnotesize, anchor=north east] at (axis cs:9e5,3.7) {$4$: Corollary~\ref{cor:log}};
\node[font=\footnotesize, anchor=north east] at (axis cs:9e5,19.2) {$2\pi^2$: the limit as $d\to\infty$};
\node[font=\footnotesize, anchor=south east] at (axis cs:700,9.2) {$G(d)$ (Theorem~\ref{thm:upper})};
\node[font=\footnotesize, anchor=north west, inner sep=1.5pt] (t2dot) at (axis cs:1.8e4,7.8) {certified bounds (Table~\ref{tab:compare})};
\draw[-stealth, thin] (t2dot.north west) -- (axis cs:1e4,9.67);
\end{axis}
\end{tikzpicture}
\caption{The number $(4-G(d))\log d$ for $8\le d\le10^6$, where $G(d)$ is the infimum of \eqref{eq:G} (Theorem~\ref{thm:upper} and Proposition~\ref{prop:limit}). Since $K(d)\le G(d)$, Theorem~\ref{thm:upper} gives $K(d)\le4-h/\log d$, where $h$ is the height of the curve at $d$. The curve is computed in floating point. The dots are $(4-T)\log d$, where $T$ is the entry in the column ``$G(d)\le$'' of Table~\ref{tab:compare} at $d=8$, $100$, $10^4$, $10^6$; since $G(d)\le T$, each dot lies on or below the curve. The dashed line is the constant $4$ of Corollary~\ref{cor:log}; the curve lies above it at every $d\ge8$ (Remark~\ref{rem:weaker}), by less than $0.05$ at $d=8$ (Remark~\ref{rem:range}), and tends to $2\pi^2$ (dotted line) as $d\to\infty$ (Proposition~\ref{prop:limit}).}
\label{fig:gapconst}
\end{figure}

\begin{remark}[The range $d\ge8$, and bounds for $\mu$]\label{rem:range}
\ifshortpaper\looseness=1 \fi Theorem~\ref{thm:upper} does not give Corollary~\ref{cor:log} at $d=7$: the number $G(7)$ of \eqref{eq:G} lies between $2.0190$ and $2.0191$, while $4-4/\log7<1.9445$. It does give $K(7)\le G(7)<2.0191$; at $d=7$ the smallest of the bounds quoted in the Introduction is $2.4842\ldots$, that of Fujikawa and Sugawa. At $d=8$, the number $G(8)$ lies between $2.0549$ and $2.0550$; so $(4-G(8))\log8$, the left end of the curve in Figure~\ref{fig:gapconst}, is less than $4.045$.

The bounds $2.0190$ and $2.0191$ for $G(7)$, and $2.0549$ and $2.0550$ for $G(8)$, are computed in interval arithmetic, with upper and lower bounds for $\mu$ from the arithmetic-geometric mean. For $0<k<1$ let $a_0=1$, $b_0=k$, $a_{n+1}=(a_n+b_n)/2$, $b_{n+1}=\sqrt{a_nb_n}$ \cite[(19.8.1)]{DLMF}. By the inequality between the arithmetic and the geometric mean, $b_n\le b_{n+1}\le a_{n+1}\le a_n$ and $a_{n+1}-b_{n+1}\le a_{n+1}-b_n=(a_n-b_n)/2$; so the two sequences have a common limit $\operatorname{agm}(1,k)$, and $b_n\le\operatorname{agm}(1,k)\le a_n$ for every $n$. By \cite[(19.8.5)]{DLMF}, $\mathcal K(k)=\pi/(2\operatorname{agm}(1,k'))$, so $\mu(r)=\pi\operatorname{agm}(1,r')/(2\operatorname{agm}(1,r))$. With $\beta_d(L)$ as in the proof of Proposition~\ref{prop:limit}, defined by the same formula for $d=7$, the upper bounds hold because $\beta_8(0.12766)<2.0550$ and $\beta_7(0.13621)<2.0191$. For the lower bounds, first let $L\ge1$: Lemma~\ref{lem:mu}(c) gives $e^{-\mu(e^{-L/d})}>e^{-L/d}/4$, so $\beta_d(L)>e^{(d-1)L/d}\ge e^{6/7}>2.35$. On an interval $L_1<L\le L_2$ with $0\le L_1<L_2\le1$ we have $\beta_d(L)\ge4e^{L_1}e^{-\mu(e^{-L_2/d})}$, as $\mu$ is decreasing. Starting from $(0,1]$, we halve an interval as long as this lower bound is at most $2.0549$ for $d=8$, or at most $2.0190$ for $d=7$. The halving stops with $1735$ intervals for $d=8$ and $644$ for $d=7$; on every one of them this lower bound exceeds $2.0549$ (for $d=8$) or $2.0190$ (for $d=7$). This proves the two lower bounds.
\end{remark}

\section{Discussion}\label{sec:discussion}

Before this paper the best upper bound for $K(d)$ at large degree was Crane's $K(d)<4-2.263/\sqrt d$ \cite{Crane2007}. Theorem~\ref{thm:upper} and Corollary~\ref{cor:log} establish $K(d)\le G(d)<4-4/\log d$ (replacing that $1/\sqrt d$ gap below $4$ by at least $4/\log d$), improving at every degree $d\ge8$ on each of the five earlier upper bounds cited in Section~1 and on Crane's numerical bounds at nine degrees (Remark~\ref{rem:earlier}). Several natural questions remain open.

\textbf{Open Problem 4.1 (Exact order of $4-K(d)$).} The companion paper \cite[Theorems~1.3 and~1.4]{Gexpanded} shows that $4-K(d)$ is of order $1/\sqrt{\log d}$ up to constant factors and a factor $\sqrt{\log\log\log d}$ for very large~$d$. Can the factor $\sqrt{\log\log\log d}$ be removed, and does $(4-K(d))\sqrt{\log d}$ have a limit as $d\to\infty$?

\textbf{Open Problem 4.2 (Moderate degrees).} Theorem~\ref{thm:upper} ($K(d)\le G(d)$) and Corollary~\ref{cor:log} give the strongest upper bounds of this paper and its companion for $8\le d\le e^{36{,}363}$, where the gaps that they leave below $4$ have order $1/\log d$ (Proposition~\ref{prop:limit}), and $G(d)$ remains stronger for still larger $d$. How large is $4-K(d)$ for moderate degrees, say $8\le d\le10^{6}$?

\textbf{Open Problem 4.3 (Smallest degree where Smale's conjecture fails).} In full strength Smale's conjecture asks whether $K(d)=(d-1)/d$; this holds for $d\le4$ \cite{DubininSugawa2009}, while $K(d)>1$ holds at degree $29{,}984$ \cite{AdamczewskiColbrook}. What is the least degree~$d$ with $K(d)>(d-1)/d$?

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}